\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,textwidth=150mm,textheight=235mm,centering]{geometry}
\usepackage[hidelinks,pdfauthor={Valjakas Djaljapayan},
 pdftitle={The Geometry and Arithmetic of Degree Jumps in Set-Theoretic Complete Intersections}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAf}{\mathbb A}
\newcommand{\FF}{\mathbb F}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\NN}{\mathbb Z_{\ge0}}

\title[Degree jumps in set-theoretic complete intersections]{The Geometry and Arithmetic of Degree Jumps in Set-Theoretic Complete Intersections}
\author{Valjakas Djaljapayan}
\date{}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\Large\bfseries\linespread{1.06}\selectfont
    \parbox{.99\textwidth}{\centering\@title\par}\par
  \end{center}}
\renewcommand{\@setauthors}{%
  \begin{center}
  \normalsize\authors\textsuperscript{a}\\[4pt]
  \small\textsuperscript{a}Department of Mathematics, National Central University\\
  No.~300, Zhongda Road, Zhongli District, Taoyuan City 320317, Taiwan\\[2pt]
  Corresponding author: \href{mailto:115281004@cc.ncu.edu.tw}{\texttt{115281004@cc.ncu.edu.tw}}
  \end{center}}
\makeatother
\begin{document}

\begin{abstract}
How large can the degree of a second equation become when
the first has the least possible degree? We study smooth rational
curves of type $(1,d)$ on a split quadric in characteristic $p>0$.
For $d=p^\nu+1$, with $\nu$ arbitrarily large, we construct
families with constant Hilbert function and least first degree
$d$ in which the least second degree jumps by the sharp factor
$p^\nu$. The minimum is taken over all first surfaces of degree
$d$. We show that such a surface must be a cone. Its vertex marks
a fibre of a map of projective lines, and the local ring of the
plane projection determines the optimal second degree.
We use this criterion to describe the degree strata and their
closures. For a second family, occurring for a set of primes of
relative density one half, retaining a minimizing mark gives
the normalization of the minimum locus. We compute its conductor,
including the nilpotent contribution where two branches meet.
In the Grothendieck ring of varieties the difference between the
classes of the normalization and its image is the class of the
affine line. Over finite fields we identify and count the pencils
for which the optimal equations exist only after extending the
ground field.
\end{abstract}
\maketitle

\section{Introduction}
In characteristic three, consider the following family of smooth
rational curves of degree eleven on a fixed quadric over an
algebraically closed field:
\[
 [u:v]\longmapsto
 \big([v^{10}:u^{10}+t u^8v^2],[u:v]\big)
       \in\PP^1\times\PP^1\subset\PP^3.
\]
The curves have the same Hilbert function. Each can be cut out
set-theoretically by two surfaces, and the least possible
degree of a presenting surface is ten. If one surface has degree ten,
the least degree of the other is
\[
                  \begin{cases}
                  99 & t=0,\\
                  891 & t\ne0 .
                  \end{cases}
\]
Allowing the surface of degree ten to vary does not reduce the
second number. The factor of nine is the largest possible for
such graphs in these degrees. In any fixed positive characteristic
the corresponding factors are unbounded as the degrees grow.

\subsection*{The two degrees}
Let $k$ be algebraically closed. A \emph{presentation} of an
integral curve $C\subset\PP^3$ is a pair of homogeneous forms
$F,G$ of positive degrees with $V(F,G)_{\red}=C$. The scheme
intersection may have multiplicity along $C$. Define
\[
 a(C)=\min_{(F,G)}\deg F,\qquad
 b_d(C)=\min_{(F,G):\,\deg F=d}\deg G ,
\]
where an empty minimum is infinity. We call $G$ a companion to
$F$. The pair $(a(C),b_{a(C)}(C))$, when finite, minimizes the
degrees in lexicographic order. In particular a degree jump
here concerns the best companion among \emph{all} first
equations of a prescribed degree.

Hartshorne and Polini \cite[Question~7.1]{HP} ask whether every
irreducible space curve has a presentation. The rational quartic
$[u^4:u^3v:uv^3:v^4]$ in their Examples~5.3(c) and~7.10(1)
illustrates the distinction between existence and optimality.
In characteristic $p>0$ this curve is a set-theoretic complete
intersection. For the same example Theorem~\ref{general} gives
$a=3$ and $b_3=4p$ if $p\ne3$, whereas $b_3=4$ if $p=3$.
The characteristic-zero question is different. There we exclude
a specified first degree for the graphs below; we do not exclude
presentations of higher degrees. For bounds in characteristic zero
for smooth rational quartics see \cite{Dja,DjaQ}.

For a morphism $\phi:\PP^1\to\PP^1$ of degree $d\ge3$, let
$C$ be the graph $(\phi,[u:v])$ on the Segre quadric.
It is a smooth curve of class $(1,d)$ and degree $d+1$.
Restriction to the quadric and the ideal $\mathcal O(-1,-d)$ give
the Hilbert function
\[
             (j+1)^2-j\max(0,j-d+1)\qquad(j\ge0).
\]
In particular it depends only on $d$. A surface of degree less
than $d$ through $C$ contains the quadric, which cannot be a
component of a presenting surface. Thus $a(C)\ge d$.

\subsection*{Sharp jumps at constant Hilbert function}
Assume $p=\operatorname{char}k>0$. To see the size of the jump,
first suppose $p\nmid d(d-2)$ and write
\begin{equation}\label{H}
 H(z)=1+\sum_{i=2}^{d-2}a_i z^i,\qquad
 h(u,v)=u^dH(v/u),\qquad \phi_H=[v^d:h(u,v)].
\end{equation}
Write $C_H$ for the corresponding graph. For a $k$-algebra $R$
let $\cA_H$ be the closed subalgebra generated by the two indicated
series and put
\begin{equation}\label{ring}
 \cA_H=R[[z^{d-1}/H,z^d/H]]\subset R[[z]],\qquad
 \cD_q(R)=\{H:z^q\in\cA_H\},\quad q=p^e,\ e\ge0 .
\end{equation}
The coefficient schemes $\cD_q$ will distinguish levels that have
identical geometric points.

\begin{main}[Sharp degree jumps]\label{A}
For the family \eqref{H},
\[
       a(C_H)=d,\qquad
       b_d(C_H)=(d+1)\min\{p^e:H\in\cD_{p^e}(k)\}.
\]
For any graph of degree $d+1$ with $a(C)=d$ and $p\nmid d$, let $q_*$ be the
first power of $p$ at least $d-1$. Then
\[
               q_*\le b_d(C)/(d+1)\le q_*^2 .
\]
Both bounds are attained within a single family for $d=n+1$,
$n=p^\nu$, where $\nu\ge1$ for odd $p$ and $\nu\ge3$ for $p=2$.

For odd $p$, on the slice $H=1+\sum_{i=2}^{p-1}t_i z^i$ one has
\begin{equation}\label{thin}
 \cD_{p^e}\big|_{\rm slice}=
 \begin{cases}
 \varnothing & e<\nu,\\
 V(t_2^{p^j},\ldots,t_{p-1}^{p^j}) & e=\nu+j,\quad 0\le j<\nu,\\
 \AAf^{p-2} & e\ge 2\nu .
 \end{cases}
\end{equation}
Thus $b_d/(d+1)$ is $n$ at the origin and $n^2$ everywhere else.
The same two values occur in characteristic two on $H=1+tz^3$.
\end{main}

\subsection*{Why a mark controls both degrees}
Suppose that $F$ has degree $d$ in a presentation. Its section
on the quadric consists of $C$ and residual rulings. The initial
step in the proof is to force these rulings to coincide and then
to show that $F$ defines a cone with vertex on $C$. Projection
from the vertex has to be injective. The vertex corresponds to a
point $P$ of the source, and removing $P$ from its fibre leaves a
divisor supported at a single point $R$. We call $(P,R)$ a
\emph{mark}; thus
\[
                      \phi^{-1}(\phi(P))=P+(d-1)R .
\]
The two points may coincide. Conversely, in positive characteristic
every mark gives a presentation. In coordinates at $R$ the plane
projection has completed local ring $\cA_H$, now with an arbitrary
complement $h$ as in Theorem~\ref{general}. Comparing coefficients
on the rulings gives two membership tests in this ring. The first
power of $p$ passing both tests, multiplied by $d+1$, is the least
companion degree for that mark. We call a mark \emph{minimizing}
if it realizes $b_d(C)$.

This use of an inner projection differs from the sufficient
criterion of Moh \cite{Moh} with centre disjoint from the curve.
For injective projections of curves on quadrics compare
\cite[\S5]{BV}. Here the residual divisor after removing the centre
is essential: the ruling can meet the graph in two distinct points
$P,R$ even when its image under projection is a single direction
with just one preimage on the projected parametrization.
We compute that fibre directly in Section~\ref{cone}.

\subsection*{The degree loci}
Changing coordinates on the target acts on the quadric by
projective transformations. We keep the source parametrized and
work on the open set $\mathcal P_d$ of base-point-free pencils in
$\operatorname{Gr}(2,H^0(\PP^1,\mathcal O(d)))$. Let $X_d$ be
the locus $a(C)=d$, and put $q(C)=b_d(C)/(d+1)$ there. Write
$S_q$ for the locus $q(C)=q$. We give loci in the Grassmannian
their reduced structures.

\begin{main}[Degree loci and fields of definition]\label{B}
Let $d\ge4$ and $p>0$. The locus $X_d$ is closed and irreducible
of codimension $d-3$ in $\mathcal P_d$. The sublevel sets of $q(C)$
are closed in $X_d$. Set $c_0=(d-1)(d-2)$ and take $g=c_0-1$
unless $p\mid d-3$, in which case take $g=c_0-d$. Then
\[
 \min_{X_d} q(C)=\min\{p^e:p^{e+v_p(d)}\in\langle d-1,d\rangle\},
 \qquad q_{\rm gen}=\min\{p^e:p^e>g\},
\]
where $e\ge0$ and the brackets denote the additive semigroup.
When $d=n+1$ with $n$ a power of $p$, the minimum locus is the
base-point-free part of a Grassmannian $\operatorname{Gr}(2,4)$.

For each power $q$ between the endpoints, a test in $d-2$
coefficients decides whether $S_q$ occurs and computes its
dimension and the inclusions among the closures. The closures
need not form a chain: for $(d,p)=(8,2)$ two of dimension eight
are incomparable.

Over a perfect field of characteristic $p$, a pencil in $X_d$
on a split quadric admits a presentation of first degree $d$
over that field if and only if a minimizing mark is rational.
Over $\FF_Q$ one has
\[
                \#X_d(\FF_Q)=Q^d(Q+1)-Q^3 .
\]
The least extension degree for an optimal presentation is at most
two, except that three also occurs for $d=4$ and $p>3$.
\end{main}

The tests use saturation on a marked coefficient space
(Theorem~\ref{classification}). Forgetting a mark can change the
degree attached to a pencil. For closed invariant conditions we
show that one mark can witness several conditions simultaneously;
this accounts for the intersection rule for closures. For exact
degrees the analogous assertion fails. We count the corrections
over finite fields in Corollary~\ref{countmarks} and
Theorem~\ref{extensions}. In degree three the ramification
divisor gives a different answer: even a quartic extension can be
necessary (Theorem~\ref{cubics} and Example~\ref{quarticexample}).

\subsection*{Normalization, conductor and descent}
The same marked pencil has a second use. On a minimum locus with
a unique minimizing mark at a general point, retaining that mark can give a
normalization. There are two ways in which the map can fail to be
an isomorphism. A single mark may move infinitesimally while the
pencil stays fixed, or a pencil may have two minimizing marks.
The first phenomenon alone produces no obstruction to descent
over a perfect field. The second produces one precisely when the
two marks are conjugate.

For our main geometric result we work in the following range:
\begin{equation}\label{range}
 r\ge3,\quad d\ge r+5,\quad p=d(d-4)-r\ \text{prime},\quad
 N=d+r+1=2b,\qquad 2\ell=(r-1)(d-1).
\end{equation}
These conditions give $p>dr$, $\gcd(d,r)=1$ and $p>N+1$.
As $d,r$ vary the primes so obtained have relative density
$1/2$ among the primes (Lemma~\ref{density}). In this range
$q(C)$ takes just the values $p$ and $p^2$ on $X_d$.

\begin{main}[The minimum locus]\label{C}
Assume \eqref{range}. Let $Y=S_p$ and let $\widetilde Y$ parametrize
pencils in $Y$ with a minimizing mark.

\smallskip
\noindent\textup{(i) Geometry.}
The locus $Y$ is irreducible of codimension three in $X_d$.
Forgetting the mark gives its normalization
$\nu:\widetilde Y\to Y$. The space $\widetilde Y$ has charts isomorphic to
open subsets of $\cD_p\times\AAf^4$, where $\cD_p$ becomes an
isolated hypersurface singularity after two eliminations.
The nonnormal locus has pure codimension three in $Y$.
In particular $Y$ satisfies $R_1$ but not $S_2$, and
\[
 \dim\operatorname{Sing}(\widetilde Y)=4,\qquad
 \dim\operatorname{Sing}(Y)=\max\{4,d-5\}.
\]

\noindent\textup{(ii) Local structure.}
At a nonnormal closed point the depth is $d-4$ for one minimizing
mark and $3$ for two. At a point with two minimizing marks take
a slice transverse to its two-dimensional orbit. The two completed
branches intersect in length $r^2+2$. The conductor quotient maps
onto the fibre product over the residue field of the two individual
conductor quotients. Its kernel has length $(r-1)^2+6$ and
nilpotency index $\lceil(r+1)/2\rceil$. It is the maximal
finite-length ideal of the transverse conductor quotient, which
has socle dimension ten.

\smallskip
\noindent\textup{(iii) Arithmetic.}
In the Grothendieck ring of varieties over $\FF_p$,
\[
                       [\widetilde Y]-[Y]=[\AAf^1].
\]
For every power $Q$ of $p$, exactly $(Q^2-Q)/2$ pencils in
$Y(\FF_Q)$ fail to admit a presentation of degrees $(d,(d+1)p)$
over $\FF_Q$. Each admits one over $\FF_{Q^2}$. The Hasse--Weil
zeta functions over $\FF_p$ satisfy
\[
                 \frac{Z(\widetilde Y,T)}{Z(Y,T)}
                         =\frac{1}{1-pT}.
\]
\end{main}

The distinction between the two kinds of nonnormal points explains
the last formula. Counting rational points ignores infinitesimal
motion of a single mark. At a pair of marks it records a gain of
one or a loss of one, according as the marks split or are exchanged.
Gluing the two individual conductor schemes only at their
closed points, on the other hand, discards the nilpotent ideal
measured in (ii).

\subsection*{The two families and the proofs}
The examples of Theorem~\ref{A} and the minimum loci of
Theorem~\ref{C} serve different purposes. In the first, the jump
is as large as possible even though the minimum locus in pencil
space is smooth. In the second there are just two values, yet the
smaller one defines a singular variety with a nontrivial conductor.
For instance, at $(d,r,p)=(9,4,41)$ the two companion degrees
are $410$ and $16810$. On a slice in $Y$ transverse to the orbit of
a pencil of pure powers, the two branches intersect in length $18$,
and the kernel in Theorem~\ref{C}(ii) has length $15$.
Over $\FF_{41}$ there are $820$ pencils in $Y$
whose optimal equations require a quadratic extension.

Section~\ref{cone} proves Theorem~\ref{A} and the criterion for
a general graph. Section~\ref{pencils} proves Theorem~\ref{B}.
Section~\ref{normal} constructs the normalization in
Theorem~\ref{C} and computes its effect on rational points;
Section~\ref{conductor} determines the completed rings and
conductors. The last three sections study the hypersurface
on the normalization. Theorem~\ref{D} compares contact along
arcs with vanishing in the Jacobian algebra. A calculation with
weighted polar directions gives a rotation action on a finite set;
we compare it with rotation of binary words. Finally we study
lifting over local rings and count jets over finite extensions.

\section{From two surfaces to one local ring}\label{cone}

\begin{lem}\label{conelemma}
No form of degree less than $d$ can occur in a presentation of $C_H$.
A degree-$d$ surface occurring in one is a cone with vertex
$P\in C_H$. Some fibre of $\phi_H$ is $P+(d-1)R$ on the parameter
line. Unless $H=1$, this is the fibre at infinity of the polynomial
$h(T,1)$ and $P=R=[1:0]$. When $H=1$ the two possible cones are
projectively equivalent by a symmetry of the curve.
\end{lem}
\begin{proof}
Every irreducible surface factor of either equation meets the other
in a curve supported on $C_H$; common factors are impossible.
By bidegree any surface of degree less than $d$ through $C_H$
contains $Q$. The quadric cannot occur since a divisor supported
on $C_H$ is not proportional to $(1,1)$. A degree-$d$ first form
$F$ must therefore be irreducible.

Write $S=V(F)$, $Q=V(Q_0)$, and let the other form $G$ have degree
$B$. The generic length along $C_H$ is $m=dB/(d+1)$ by B\'ezout.
The divisor $S|_Q$ consists of $C_H$ with multiplicity one plus a
sum of rulings of total multiplicity $d-1$. Thus at the generic
point of $C_H$ the equation $Q_0$ generates the maximal ideal of the
one-dimensional local ring of $S$. This ring is regular, and $G$
has order $m$. Thus $Q_0^m$ belongs to $(F,G)$ after localization
at $I_{C_H}$. This complete intersection is unmixed with sole
minimal prime $I_{C_H}$, hence primary. Contracting and taking
homogeneous parts gives
\begin{equation}\label{residual}
                      Q_0^m=AF+DG,\qquad \deg D=2m-B>0 .
\end{equation}
On $S$, $D$ is a unit at that generic point. Its vanishing set
is precisely the union of the residual rulings: it is pure of
dimension one, is contained in $Q$, and contains each residual
line because $G$ is generically nonzero there. The complete
intersection $V(F,D)$ is connected, as its Koszul resolution gives
$H^0(\mathcal O_{V(F,D)})=k$. Lines of the same ruling are disjoint.
Thus $S|_Q=C_H+(d-1)L$ for a single line $L$.

A general plane through $L$ cuts out $tL+E$ on $S$ and $L+M$ on
$Q$, with $L$ not a component of $E$, $\deg E=e=d-t\ge1$.
Indeed, put $Z=L\cap M$ and $T=C_H\cap M$. Then $Z\notin C_H$
for the general plane, and $T$ is a single reduced point since
the second projection is an isomorphism. Restricting $F$ first
on $Q$ and then to $M$ gives $(d-1)Z+T$. The fixed part $tL$
accounts for $tZ$, so $t\le d-1$ and $E|_M=(e-1)Z+T$.
Neither $Q_0$ nor $G$ is a zero divisor on $E$,
even if $E$ is nonreduced: no component lies in $Q$ or $C_H$.
In $\mathcal O_{E,x}$ the inclusion $(Q_0^m)\subseteq(G)$ from
\eqref{residual} gives $I_x(E,G)\le m I_x(E,Q_0)$ by the filtration
by powers of the nonzerodivisor $Q_0$.
If $e\ge2$, at least one of the $e$ intersections with $L$ is
spent at $Z$. The sum of $I_x(E,Q_0)$ at points of $C_H$ is
therefore at most $(e-1)+1=e$. This gives $eB\le em$, impossible.
Hence $E$ is a line. The point $T$ accounts for at most $m<B$
zeros of $G$ on $E$, so $E\cap L$ belongs to $C_H\cap L$.
It varies rationally in a finite set and is constant, say $P$.
The point $T$ sweeps a dense open subset of $C_H$, so the lines $PT$
fill the cone from $P$ over the projected curve, which must be $S$.

In coordinates centered at $P$ write the parametrization as
$[\lambda A_0:\lambda A_1:\lambda A_2:B_0]$, with $\lambda$ linear
vanishing at $P$ and $B_0(P)\ne0$. After division by $\lambda$ the
three forms have degree $d$ and no common zero. On a general ruling
$G$ has order exactly $m$ at $T$ by \eqref{residual}, since $D(T)\ne0$
and $Q_0$ cuts the ruling simply there. Hence
\begin{equation}\label{identity}
           G(A_0,A_1,A_2,W)=c(\lambda W-B_0)^m,\quad c\in k^* .
\end{equation}
Indeed the linear form on the right is primitive. Divisibility over
the parameter function field descends by Gauss' lemma, and the two
weighted degrees agree for weights $1,1,d$ on $u,v,W$.
If two parameters have the same projected point, rescale to make the
triples equal. The right side cannot be constant for just one of them,
and otherwise forces the same point of the graph. Thus the projection
is injective. The fibre over the direction of $L$ is the fibre of
$\phi_H$ minus $P$, by dividing the equations of $L$ by $\lambda$.
It must be supported at a single point $R$.

A finite fibre of this kind would give
$h(T,1)-c'=(T-\alpha)^{d-1}(T-\beta)$ with
$\beta=-(d-1)\alpha$ by centering. Its derivative is
$d(T-\alpha)^{d-2}(T+(d-2)\alpha)$. Since $h'(0,1)=0$ (derivative
in the first variable), our characteristic assumption forces
$\alpha=0$ and hence $H=1$. At $H=1$ swapping $u,v$ and the target
coordinates exchanges the two possibilities.
\end{proof}

\begin{lem}\label{gap}
Let $c_0=(d-1)(d-2)$. For $H\in R[z]$ of degree at most $d$
with constant term one, over any coefficient ring $R$ as above, one has
$z^{c_0}R[[z]]\subseteq\cA_H$, and for $D\in R[[z]]$,
\begin{equation}\label{gaps}
 D\in\cA_H\quad\Longleftrightarrow\quad
 [z^{1+i+dj}]H^jD=0
 \quad(i,j\ge0,\ i+j\le d-3).
\end{equation}
\end{lem}
\begin{proof}
Products of total degree $l$ of the two generators have successive
initial orders $[l(d-1),ld]$ with coefficient one. Below $c_0$ the
intervals are disjoint, and from $c_0$ on they cover every order.
Successive subtraction leaves a unique remainder on the gaps
$1+i+dj$ in \eqref{gaps}, with unit pivots even over nonreduced rings.
To see that the displayed functionals annihilate all products, set
$T=1/z$, $g=T^dH(1/T)$. The functional takes the $T^{-1}$
coefficient after multiplication by $T^ig^j$. A product is
$T^a/g^l$ with $0\le a\le l$. For $l\le j$ the result is polynomial;
for $l>j$ its highest possible power is at most
$i+j-(d-1)\le-2$. On gap remainders the functionals are unit
triangular.
\end{proof}

\begin{proof}[Degree formula in Theorem~\ref{A}]
Use the cone at infinity. Now $\lambda=v$,
$(A_0,A_1,A_2)=(uv^{d-1},v^d,h)$ and $B_0=uh$.
The image in the plane has degree $d$ and the parametrization is
injective, since $A_0/A_1=u/v$ off infinity. The cone is defined by
the same irreducible degree-$d$ plane equation.

A binary form $P$ of degree $dL$ is a degree-$L$ polynomial in the
$A_i$ precisely when $P(1,z)/H^L\in\cA_H$. For sufficiency take the
first remaining order $j\le dL$. It is a nongap. For
$l=\lceil j/d\rceil$ put $i=dl-j$; then $0\le i\le l$.
Subtract a scalar multiple of $A_0^iA_1^{l-i}A_2^{L-l}$ to raise
that order. This terminates by the degree bound on the numerator.

Write $B=(d+1)M$, $m=dM$. The coefficient of $W^j$ on the right of
\eqref{identity}, divided by $H^{B-j}$ at $u=1$, is, up to a unit
scalar and sign,
\[
                         \binom mj z^j/H^M .
\]
As $p\nmid d$, the first positive surviving index is
$q=p^{v_p(M)}$, and all surviving indices are multiples of $q$.
Dividing by the unit at $j=0$ forces $z^q\in\cA_H$.
Conversely, $H^M$ is a unit in $R[[z^q]]$, so this condition lifts
every coefficient. For field points the identity cuts out precisely
the graph: away from the vertex each ruling gives the graph point or,
over $P$, no point; the vertex is included because $m<B$.
The conductor ensures some $q$ always works. Minimizing over $M$
and using Lemma~\ref{conelemma} proves the formula.
\end{proof}

Over Artin rings the same argument concerns the lifting of the
\emph{normalized identity} \eqref{identity} with $c=1$. Equality of
reduced supports alone cannot detect nilpotent parameters.

\begin{thm}\label{general}
Let $C$ be any smooth graph of a morphism of degree $d\ge3$ to
$\PP^1$, embedded by the Segre map, over an algebraically closed
field. In positive characteristic, $a(C)=d$ if and only if some
fibre has the form $P+(d-1)R$, allowing $P=R$.
For each such fibre put $R=[1:0]$, write the morphism as
$[\lambda v^{d-1}:h]$ with $h(1,0)=1$ and
$\lambda=v$ if $P=R$, $\lambda=u$ otherwise, and set $H=h(1,z)$.
No centering condition on $H$ is imposed here.
The value of $b_d(C)/(d+1)$ is the minimum, over these fibres,
of the first $q=p^e$ satisfying
\begin{equation}\label{both}
              H^q\in\cA_H,\qquad z^{q p^{v_p(d)}}\in\cA_H .
\end{equation}
If there is no such fibre, $b_d(C)=\infty$. In characteristic zero
$b_d(C)=\infty$ for every such graph.
\end{thm}
\begin{proof}
All of Lemma~\ref{conelemma} up to the finite-fibre derivative
calculation applies to every graph, regardless of characteristic.
Order the Segre coordinates as $[uv^d:v^{d+1}:vh:uh]$
for $P=R$, and $[u^2v^{d-1}:uv^d:uh:vh]$ for $P\ne R$.
Dividing the first three by $\lambda$ thus gives the same plane
triple as in Theorem~\ref{A}, with $B_0=uh$ and $vh$, respectively.
For $P\ne R$ take the coefficient of $W^{m-j}$ instead of $W^j$.
Indeed at $u=1$ the right side, up to a common scalar, is
$(W-zH)^m$, and $B-(m-j)=M+j$. Thus the normalized coefficient
is $(-1)^j\binom mj z^j/H^M$ with $m=dM$.

In characteristic zero the first positive index is one, impossible
because $z\notin\cA_H$. Otherwise $j=0$ requires $H^M\in\cA_H$,
equivalently $H^q\in\cA_H$ for $q=p^{v_p(M)}$: take the unique
$(M/q)$th root with constant one by completeness. The first surviving
positive index is $q p^{v_p(d)}$ and all surviving indices are multiples
of it. Hence \eqref{both} is necessary and sufficient. Both conditions
hold for $q$ at least the conductor; the first uses $H^q-1\in z^q k[[z]]$.
Minimizing as before proves the assertion.
\end{proof}

The characteristic restriction in Theorem~\ref{A} matters.
Take $d=5,p=3,H=1-z^2-z^3$. At the mark at infinity the first
possible power is $9$, but it fails: the $(i,j)=(0,2)$ test
for $z^9$ is $[z^2]H^2=-2\ne0$. The next power $27$ works
by the conductor. Yet $h(T,1)+1=(T-1)^4(T+1)$ gives a second
mark. In coordinates with the two repeated points at the
coordinate points, the complement at this off-diagonal mark is
the pure power from infinity, giving $H=1$ there.
Here the coordinates fix $R$ but need not be adapted to $P$;
the shear calculation at the start of Section~\ref{pencils}
shows that the two tests are unchanged. Now
$9=4+5$ suffices, so the true $b_5$ is $54$, not $162$.
If instead $p\mid d$, take $d=4,p=2,H=1$: the two tests of
\eqref{both} hold at $q=1$, although $z\notin\cA_H$.

\begin{prop}\label{tower}
Write $J_q$ for the ideal of $\cD_q$ in the normalized coefficient
space \eqref{H}. Then $J_{pq}\subseteq J_q^{[p]}$, where brackets mean the ideal of
$p$th powers. In particular the orders on arcs grow at least by
a factor $p$ until they become infinite.
\end{prop}
\begin{proof}
Use the universal coefficients and write $z^q$ as an element of
$\cA_H$ plus its gap remainder. The remainder coefficients generate
$J_q$ by Lemma~\ref{gap}. Raise to the $p$th power and project again.
\end{proof}

\begin{proof}[Proof of \eqref{thin}]
The first positive order is $n$ and the conductor is $n(n-1)$,
giving the two outside cases. In the middle put $a=p^j$ and
$X=z^n/H$. Then
\[
                 z^{na}-X^a=X^a\sum_{i=2}^{p-1}t_i^a z^{ia}.
\]
If any coefficient survives, the first such term has order
$na+ia$ strictly between $a(n+1)$ and $(a+1)n$, since $a<ia<n$.
This is a gap, even for a nonzero nilpotent coefficient. Conversely
the vanishing of all these coefficients suffices. This proves the
scheme equality for every test ring.
\end{proof}

Thus in \eqref{thin} the intermediate schemes have the same geometric point but
lengths $p^{j(p-2)}$. On an arc through that point their contact orders
are $p^j\min_i\ord t_i$. For $p=3$, $n=9$ the three stages at
$q=9,27,81$ have ideals $(t),(t^3),(0)$; the two values of $b_{10}$
are $99$ and $891$.

\begin{proof}[The uniform bounds in Theorem~\ref{A}]
Take any minimizing mark of a graph with $a(C)=d$ and $p\nmid d$.
By \eqref{both}, $z^q$ must belong to $\cA_H$. Its order is
at least $d-1$, so $q\ge q_*$. Conversely $q_*^2\ge(d-1)(d-2)$
puts $z^{q_*^2}$ in the conductor, and $H^{q_*^2}-1$ is there
as well by Frobenius. This proves the bounds independently of
the choice of the first surface. For $d=p^\nu+1$ we have
$q_*=p^\nu$, and \eqref{thin} attains both bounds for odd $p$.
\end{proof}

\begin{proof}[Characteristic two in Theorem~\ref{A}]
Put $X=z^n/(1+tz^3)$. At $q=na$, $a=2^j$, $0\le j\le\nu-2$,
the identity $z^{na}-X^a=t^aX^az^{3a}$ gives the ideal $(t^a)$,
since $a<3a<n$. For $a=n/2$ a second subtraction is necessary:
\[
       z^{na}-X^a-t^aX^{a+1}z^a=t^{a+1}X^{a+1}z^{a+3}.
\]
The subtracted monomial belongs to $\cA_H$ since $Xz$ does.
As $a+1<a+3<n$ for $n\ge8$, the right side starts in a gap
whenever its coefficient survives. The ideal at this last step is
therefore $(t^{a+1})$. The initial order and conductor settle all
other powers. Thus the last thickening has one extra order beyond
the bound from Proposition~\ref{tower}.
\end{proof}

\section{Degree loci and fields of definition}\label{pencils}

We prove Theorem~\ref{B}. Assume $p>0$ and, until the
discussion of cubic pencils, $d\ge4$. Mark a pencil $\Lambda$ by a pair $P,R$ with
$\lambda L^{d-1}\in\Lambda$, where the linear forms $\lambda,L$
vanish at $P,R$ respectively. The incidence variety $I_d$ is open
in a projective bundle over $\PP^1\times\PP^1$: we choose a line
modulo the specified form and impose base-point-freeness.
Thus $I_d$ is irreducible of dimension $d+1$. Its projection to
$\mathcal P_d$ is proper with image $X_d$ by Theorem~\ref{general}.
Two distinct marks give independent forms since $d-1>1$.
They determine the pencil, so pencils with two marks, even with
one mark retained, have dimension at most four.
This proves generic uniqueness on geometric points and the claimed
codimension, since $\dim\mathcal P_d=2d-2$. We do not infer
separability from this argument.

Locally take $L=v$, a complement $h$ with $h(1,0)=1$, and
$H=h(1,z)$. Condition \eqref{both} is closed by \eqref{gaps}.
It works also across $P=R$. Adding a multiple of $\lambda v^{d-1}$
to $h$ changes $H$ only in degrees $d-1,d$. The quotient of the
new series by the old one is a unit of $\cA_H$; applying the
inverse change shows equality of the two subalgebras. A shear
replaces $z$ by $z/(1+cz)$ and $H$ by $H/(1+cz)^d$ in transported
coordinates. The generators change by an invertible linear combination.
Writing $Q'=qp^{v_p(d)}$, membership of $z^{Q'}$ is unchanged,
since its new expression is $z^{Q'}/(1+c^{Q'}z^{Q'})$.
Once it holds, $(1+cz)^{dq}$ is a unit of the ring, so the other
condition is invariant as well. Rescalings are harmless. Hence
we need not adapt coordinates to $P$. Taking $p$th powers preserves
both tests, so the image of the marked locus for $q$ is exactly
the sublevel set $q(C)\le q$, closed by properness.

\subsection*{The two endpoints}
The order of $z^{Q'}$ must be in $\langle d-1,d\rangle$.
For the pencil spanned by $u^d,v^d$ this suffices since $H=1$.

For the generic value take $H=1+h_1z+\cdots+h_dz^d$ with independent
coefficients: allowing arbitrary complements dominates $I_d$.
The largest gap in \eqref{gaps} is $c_0-1$, with $j=d-3,i=0$.
If $p\mid d-3$ this gap is $1$ modulo $p$ and, for $q>1$,
neither test sees it: $H^{d-3}$ and both series being tested
have support in multiples of $p$. The next gap is $c_0-d$,
with $j=d-4,i=1$. Hence $q>g$ always suffices.

If $q<d-1$, the term $h_1^qz^q$ prevents $H^q$ from belonging
to the ring generically. Now let $d-1\le q\le g$ and take the
indices $i,j$ of the gap $g$ just specified. Then $p\nmid j$ and
$0\le g-q\le dj$. Every coefficient of $H^j$ through degree $dj$
is a nonzero polynomial. Indeed, writing $j=\sum j_b p^b$, the
factor $(H^{j_b})^{p^b}$ has support $p^b[0,dj_b]$ on the integers.
The first interval has length at least $d$ and each later
nontrivial spacing is at most $j\le d$, so the sum has no gaps.
There is no cancellation since the exponents of the $h_i$ recover
the individual digit choices in base $p$. Thus $[z^g]H^{j+q}$ contains
the nonzero contribution $h_1^q[z^{g-q}]H^j$, with no cancellation
since $j<q$. The first test in \eqref{both} fails generically.
Generic uniqueness of the mark proves the formula on $X_d$.

For $d=n+1$, $n$ a power of $p$, the minimum is $n$.
Writing $X=z^n/H$, compare $z^n$ with $X+cXz$ modulo $z^{2n}$.
Membership requires $H\equiv1+h_1z\bmod z^n$. This suffices since
\[
        z^n(1-h_n X-h_{n+1}Xz)=X+h_1Xz .
\]
Thus both forms belong to the coordinate-independent space
$\langle u^{n+1},u^nv,uv^n,v^{n+1}\rangle$: this is the span of
products of a linear form and an $n$th power of a linear form,
since $n$ is a power of the characteristic. Conversely every
projective line in this space meets the Segre quadric of products
$\lambda L^n$, since $k$ is algebraically closed. This proves the
minimum-locus assertion. The generic value is $n^2$ except for
$n=4$ when it is $8$, by the formula above.

\subsection*{All intermediate degrees}
We give an effective classification, including closure relations,
for every pair $(d,p)$. It works with $d-2$ variables, even when
the map from the marked space is inseparable. The output concerns
reduced loci; for infinitesimal information one must keep the
original equations.

Let $R_0=k[h_1,\ldots,h_{d-2}]$, $H=1+\sum h_i z^i$ and
$Q'=q p^{v_p(d)}$. With $q=p^e$, form the two ideals
\begin{align}
 I_q&=\big( [z^a]H^{j+q},\ [z^{a-Q'}]H^j:
        a=1+i+dj,\quad i,j\ge0,\quad i+j\le d-3\big),
        \label{low}\\
 K_q&= I_q:I_{q/p}^{\infty},\qquad I_{1/p}=(1).
        \label{saturate}
\end{align}
Negative indices give zero. Let $S_q=\{C\in X_d:q(C)=q\}$,
where $C$ stands for the graph up to the choice of basis of its
pencil. For a closed set $Z$ of coefficients stable under changes
of the marked coordinates let $M(Z)$ be the pencils admitting a
mark whose low coefficients lie in $Z$. This is a proper image.
All coefficient sets used below are stable: the coordinate changes
preserve both tests together, are invertible on the truncated
series, and preserve set differences and their closures.

\begin{thm}\label{classification}
Run through the powers $1\le q\le q_{\rm gen}$. The layer $S_q$
occurs exactly when $K_q\ne(1)$. For every nonempty layer,
\[
   \dim S_q=3+\dim(R_0/K_q),\qquad
   \overline{S_q}=M(V(K_q)).
\]
For any two indices one has
\[
  \overline{S_q}\subseteq\overline{S_{q'}}
       \quad\Longleftrightarrow\quad K_{q'}\subseteq\sqrt{K_q}.
\]
Intersections of these closures are obtained by adding the
corresponding coefficient ideals before applying $M$. This is
an equality of underlying closed sets, not of intersection schemes.
\end{thm}
\begin{proof}
By \eqref{both} and \eqref{gaps}, $M(V(I_q))$ is the sublevel
set. The two missing high coefficients do not affect the ring or
either test, by division by a unit. Over a chart of the marks,
choose one of the two high coefficients to be zero using the
marked form. The other is free subject to base-point-freeness.
For $P\ne R$ this excludes just one value, and for $P=R$ none.
Thus every component of a low locus gains three dimensions on
marking. Its general pencil has finitely many marks: $P\ne R$
gives a simple point in a fibre, hence separability, and each
mark requires a ramification point. This uses neither separability
nor quasi-finiteness of the entire incidence projection.

For an invariant locally closed coefficient set $Z$, write
$I(Z)$ for its marked locus and $M(Z)$ for the image. Put
$I^\circ=\{P\ne R\}$ and denote the projection by $\pi$.
We claim the following equality of sets for every invariant
\emph{closed} $Z$:
\begin{equation*}
     I^\circ\cap\pi^{-1}M(Z)=I^\circ\cap I(Z).
\end{equation*}
Every nonempty such $Z$ contains the zero vector by scaling
with weights $\wt h_i=i$. Two different marks have distinct
repeated points since forms in the pencil vanishing at the same
point are proportional. In coordinates adapted to these two
points the pencil is
\begin{equation}\label{twopencil}
        \langle (v+A u)v^{d-1},(u+Bv)u^{d-1}\rangle .
\end{equation}
Put the specified off-diagonal mark first, so $A\ne0$.
With the other form as complement at each mark, the low series are $1+Bz$ and $1+Az$. If $B\ne0$, scaling
identifies them. If $B=0$, the \emph{first} mark has zero low
vector and works for every nonempty closed $Z$. This proves the
claim. Thus any off-diagonal mark witnesses membership in
all invariant closed sets whose images contain that pencil.
If there is no off-diagonal mark, either there is a single mark
or each pair has $A=B=0$, so again the marks agree.
This proves that $M$ preserves finite intersections of invariant
closed sets, without a bound on the number of marks.

In each product chart on the marks the low-coefficient projection
is open and surjective, even when restricted to $I^\circ$.
Also $I^\circ\cap I(Z)$ is dense in $I(Z)$ for every invariant
locally closed $Z$, by varying the two points and the free
coefficient. Thus $\overline{I^\circ\cap I(Z)}=I(\overline Z)$.
For invariant closed $Z,Z'$ we have
\[
 \pi(I^\circ\cap I(Z\setminus Z'))\ \subseteq\
 M(Z)\setminus M(Z')\ \subseteq\ \pi(I(Z\setminus Z')).
\]
By the claim for $Z'$ the first inclusion holds. Both bounds give
$\overline{M(Z)\setminus M(Z')}=M(\overline{Z\setminus Z'})$
by properness. Also $M$ reflects inclusions: every vector of
$Z\setminus Z'$ has an off-diagonal lift. Apply these facts to
$V(I_q),V(I_{q/p})$ and use the saturation in \eqref{saturate}
and the dimension calculation above.
\end{proof}

\smallskip
\noindent\emph{The exceptional fibre.}
The only positive-dimensional geometric fibre of $I_d\to X_d$
occurs for $d$ a power of $p$ at $\langle u^d,v^d\rangle$.
Indeed separable maps have only finitely many marks; inseparable
ones have no simple fibre point, so all their marks are diagonal.
Infinitely many pure powers in a pencil put the whole pure-power
curve in it, including $u^d,v^d$ and $(u+v)^d$. If $d$ is not a
power of $p$, the coefficient at $j=p^{v_p(d)}<d$ in
$(1+z)^d=(1+z^j)^{d/j}$ rules this out. Conversely the exceptional
fibre is the reduced diagonal $\PP^1$: in $(v-bu)(v-au)^{d-1}$
the coefficient of $uv^{d-1}$ is $a-b$, and all other conditions
vanish on $a=b$. The other affine chart is symmetric.

\smallskip
\noindent\emph{The discrepancy before taking closures.}
Put $q_0=\min_{X_d}q(C)$, let $q_1$ be the first $p$-power
with $z^{q_1}\in\cA_{1+z}$, and let $\mathcal O$ be the source
$\mathrm{PGL}_2$-orbit of $\langle(v+u)v^{d-1},u^d\rangle$. Then
\[
 M\big(V(I_q)\setminus V(I_{q/p})\big)\setminus S_q
 =
 \begin{cases}
   \mathcal O & q=q_1>q_0,\\
   \varnothing & \text{otherwise}.
 \end{cases}
\]
Indeed a pencil in the difference must admit two marks with
different values. In \eqref{twopencil} exactly one of $A,B$
must then be zero. Rescaling and interchanging the two points
gives the indicated orbit. Its two displayed marks have values
$q_0$ and $q_1$, since $(1+z)^q=1+z^q$ and $z^q\in\cA_{1+z}$
implies the second test in \eqref{both}. Its stabilizer is finite:
the map is separable, so the stabilizer permutes a finite set of
marks, and fixing the two displayed marks fixes three distinct
source points. Thus $\dim\mathcal O=3$.

If $d$ is a power of $p$ then $q_0=1$ and
$q_1=d^2$ for odd $p$, $q_1=d^2/2$ for $p=2$. Powers below $d$
have order below $d-1$. For $q=dh$ with $h$ a power of $p$,
the only possible nonzero gap test for $z^q$ has $j=h$:
smaller indices give negative degrees in $(1+z)^j$, and larger
ones give degrees above $j$. Since $(1+z)^h=1+z^h$, failure
occurs exactly at $i=h-1$ when $2h\le d-2$. This proves the
two formulas. In this case $\mathcal O$ is dense in $S_1$:
the test on $H$ forces all low coefficients to vanish.
In coordinates adapted to an off-diagonal mark attaining $1$,
the pencil is then $\langle uv^{d-1},u^d+bv^d\rangle$, $b\ne0$,
after removing the $uv^{d-1}$ term of the complement. The second form
is a pure power and gives a diagonal mark, so the pencil belongs to
$\mathcal O$. Use density of the off-diagonal lifts as above.

\smallskip
\noindent\emph{Computation.}
Theorem~\ref{classification} gives a terminating prescription, not
a claim of polynomial
complexity. For each generator $u$ of the preceding ideal eliminate
$T$ from $(I_q,1-Tu)$ and intersect the resulting ideals.
For a nonunit $K_q$ take the supports of the monomial generators
of an initial ideal of $K_q$. If $\tau$ is the smallest number of
variables meeting all supports, the dimension of $S_q$ is $d+1-\tau$:
pass to the initial ideal, which preserves dimension, and use the
coordinate subspaces of a monomial zero set. Test inclusion by
$1\in(K_q,1-Tu)$ for each generator $u$ of $K_{q'}$.
These computations work over $\FF_p$ and then extend to $k$.

The supplied classifier can instead eliminate the auxiliary variables
from $(I_q,1-\sum_u T_u u)$ at once. When $p\nmid d$ it uses
centered coordinates for $h_2,\ldots,h_{d-2}$, retaining $h_1$
as a free coordinate. The program simplifies equations up to
equality of zero sets; its output need not generate $K_q$ itself.
It tests containment of whole layer closures, not the finer
partition below.

For a refinement with the frontier condition take the geometric
irreducible components of the coefficient sublevels, then repeatedly
include the components of pairwise intersections. This terminates
by descending dimension: incomparable irreducible members intersect
in smaller dimension. Changes of parameter fixing $R$ form a
connected group (translations and scalings in the other chart),
so each component is invariant. Its marked family is irreducible by
the local product description. Apply $M$ and subtract from each
image all strictly smaller members in it. Since $M$ preserves
finite unions and intersections and reflects inclusions, each pencil
belongs to a unique minimal member: the intersection of all members
containing it is a finite union of members. Each piece is dense in
its irreducible member, and each closure is a union of pieces.
No smoothness of these pieces is asserted.

\begin{ex}\label{eight}
In characteristic two with $d=8$ all seven powers occur. Put
$B_*=h_1^3h_5+h_2^4$. The following ideals define the
\emph{reduced} coefficient closures of the exact layers.
\[
\begin{array}{ccll}
\toprule
 q&\dim S_q&\sqrt{K_q}&\text{successive test indices }(j,a-8j)\\
\midrule
1&3&(h_1,\ldots,h_6)&(0,1),\ldots,(0,6)\\
2&4&(h_1,h_2,h_3,h_5,h_4^3+h_6^2)&(0,2),(0,4),(0,6),(1,2),(1,4)\\
4&5&(h_1,h_2,h_3,h_5)&(0,4),(1,2),(1,4),(2,4)\\
8&6&(h_1,h_2,h_3)&(1,1),(2,4),(3,3)\\
16&8&(h_1)&(2,2)\\
32&8&(B_*)&(5,1)\\
64&9&(0)&\text{none}\\
\bottomrule
\end{array}
\]
Indeed $z^{8q}=(z^8/H)^qH^q$, so only the first test is needed.
Expand $H^{j+q}=H^j\sum h_i^q z^{iq}$ with $h_0=1$.
Taking radicals after each preceding pivot, the rows $2,4,8,16$
give respectively
\[
 (h_1^2,h_2^2,h_3^2,h_5^2,h_4^3+h_6^2),\quad
 (h_1^4,h_2^5,h_3^4,h_5^4),\quad
 (h_1^9,h_2^{10},h_3^9),\quad (h_1^{18}).
\]
Substitution makes all remaining tests zero in each row.
At $32$ the only nonzero test is $h_1^{33}B_*$; removing the
preceding sublevel leaves the irreducible hypersurface $B_*=0$
as closure (use primitivity in $h_5$).

Thus the closures through $8$ form a chain, followed by
\emph{incomparable} closures at $16$ and $32$, both contained
in the last closure. Their intersection is $M(V(h_1,h_2))$
of dimension seven. It meets but does not contain $S_{16}$.
Splitting $S_{16}$ along that intersection suffices for the
frontier condition. Values can also be missing: at $d=4,p=2$
the sublevels at $2,4$ both reduce to $h_1=0$ by \eqref{low},
so $4$ does not occur.

The closure in the difference formula is essential. Return to
$d=8,p=2$. At
$\Lambda=\langle (v+u)v^7,u^8\rangle$ the first mark has low
series $1$, so $q(\Lambda)=1$. At the second mark $H=1+z$:
the test at $16$ fails since $[z^{18}]H^{18}=1$, while the
tests at $32$ hold by the table. Thus $\Lambda$ lies in
$M(V(I_{32})\setminus V(I_{16}))$ but not in $S_{32}$.
\end{ex}

\begin{prop}\label{skipped}
Let $d=n+1$, $n=p^\nu$, $\nu\ge3$. Then $np$ never occurs.
Every $na$ with $n=ac$, $a,c$ powers of $p$ and $a\ge c$
occurs. In particular for $\nu=3$ the values are exactly
$n,np^2,n^2$.
\end{prop}
\begin{proof}
Center $H$ by a shear, so $h_1=0$, and discard the two high
coefficients. Since $p\nmid d$ it suffices to test $z^{na}$.
The tests with $j<a$ are void; for $j=a+b\le n-2$ they ask for
the coefficients of $H^{a+b}$ strictly between $bn+a+b$ and
$bn+n$ to vanish.

First let $a=p$, $c=n/p$. The $b=0$ tests force
$h_2=\cdots=h_{c-1}=0$. If $H\ne1$, let the first nonconstant
term lie in the block $[bc,(b+1)c)$ with $1\le b<p$.
Since $\deg H^b<bn$, the tests at this $b$ give
\[
 \Phi H^b\equiv A+Bz^p\pmod {z^n},\qquad
 \Phi=\sum_{i=0}^{c-1} h_{bc+i}^p z^{pi},\quad
 A=h_{bc}^p,\quad B=h_{bc+1}^p .
\]
Indeed the other nonconstant blocks of $H^p$ start too late
and $c>p+b$. If $A=0$ then $B\ne0$ and division by $z^p$
forces $H^b$, hence $H$, to be supported on multiples of $p$
modulo $z^{n-p}$, contradicting $h_{bc+1}\ne0$ since
$bc+1\le n-c+1<n-p$ and $p\nmid bc+1$.
Here and below the $b$th root with constant term one is unique.
If $A\ne0$, the same support conclusion holds modulo $z^n$, so
$B=0$. Whenever the support of $H$ lies in multiples of $p^i$
with $p^i\mid c$, that of $\Phi$ lies in multiples of $p^{i+1}$.
Thus so does the support of $H$; iteration gives $H=1$.
The reduced sublevel is therefore the minimum locus.

For $a\ge c\ge2$, take $H=1+z^c$. For $b=0$ use $H^a=1+z^n$.
For $b\ge1$ one has $n+bc\le bn+a+b$. At the preceding power
the $b=0$ test fails at degree $n/p$. Apply
Theorem~\ref{classification}; $c=1$ is the generic value.
\end{proof}

\subsection*{Counting after forgetting the mark}
Use the models over $\FF_p$ given by the coefficient equations
and the incidence projection. A pencil defined over $\FF_Q$ in $X_d$ need
not admit an $\FF_Q$-rational mark. The value refers to the
minimum over \emph{geometric} marks.

\begin{cor}\label{countmarks}
For $d\ge4$ put $L_q=V(I_q)\setminus V(I_{q/p})$ and take
$q_0,q_1$ from the discrepancy formula following
Theorem~\ref{classification}. For any power $Q$ of $p$,
\[
 \#S_q(\FF_Q)=Q^2(Q+1)\#L_q(\FF_Q)
        -Q\,{\bf1}_{q=q_0}-(Q^3-Q)\,{\bf1}_{q=q_1}.
\]
In particular $\#X_d(\FF_Q)=Q^d(Q+1)-Q^3$. The Hasse--Weil zeta
function of $X_d$ over $\FF_p$ is
\[
          Z(X_d,T)=\frac{1-p^3T}{(1-p^dT)(1-p^{d+1}T)} .
\]
\end{cor}
\begin{proof}
The first term counts rational marks of exact value $q$.
There are $Q+1$ choices of $R$. For $P=R$ the free high
coefficient has $Q$ choices; for each of the $Q$ other $P$
there are $Q-1$. The marked charts can be chosen over $\FF_Q$.

For a separable map, $j$ distinct marks require
$j(d-2)\le 2d-2$: the nonzero differential is a section of
$\mathcal O(2d-2)$ and vanishes to order at least $d-2$ at
each repeated point. An inseparable map has only diagonal marks.
Three would put $u^d,v^d,(u+v)^d$ in the pencil in suitable
coordinates. This forces $d$ to be a power of $p$, and gives
the exceptional pencil already described. In that case count
this pencil separately: it contributes once instead of $Q+1$
times at $q_0$.

For the remaining pencils, consider Frobenius-stable unordered
pairs of marks. In \eqref{twopencil} the repeated points determine
the coordinates up to scaling and ordering, and base-point-freeness
means $AB\ne1$. For each split pair of points fix an ordering and
use rational coordinates. For a conjugate pair choose conjugate
linear forms over $\FF_{Q^2}$, so $B=A^Q$. There are $Q(Q+1)/2$
split and $Q(Q-1)/2$ conjugate pairs of points. For a split pair
of marks subtract one occurrence of the larger value (one copy
in case of a tie); for a conjugate pair add one occurrence of the
common value. This corrects the count for exactly two marks.
Apply the rule to all stable pairs outside the exceptional pencil
and correct for triples below.

A zero coefficient gives value $q_0$ at the opposite mark, a nonzero
one gives $q_1$. If $A=B=0$ and $d$ is not a power of $p$, the
net correction is $-Q$ at $q_0$, the same as for the exceptional
pencil in the other case. Exactly one zero occurs only for split
pairs and gives $-Q(Q+1)(Q-1)$ at $q_1$. With both nonzero, the
numbers per pair are $(Q-1)(Q-2)$ and $Q^2-Q-2$, respectively:
in the second case exclude zero and the norm-one elements.
Their contributions at $q_1$ cancel.

Three marks remain possible only for $d=4$. Put the repeated
points at $0,\infty,1$. The third form, with nonzero leading
and constant coefficients, is
\[
 (z-1)^3(z+C)=z^4+(C-3)z^3+3(1-C)z^2+(3C-1)z-C .
\]
Comparing with $z^3(z+A),1+Bz$ gives $A=C-3$, $-CB=3C-1$
and $3(1-C)=0$. For $p=3$ this forces $AB=1$; for $p=2$
it gives the exceptional pencil. For $p>3$ there is exactly one
pencil per unordered triple, with $A=B=-2$. All three values are
$q_1$. This correspondence is Galois-equivariant by uniqueness.
For Frobenius of cycle type $1+1+1$, $1+2$, $3$, respectively,
the preceding count gives $0,2,0$ instead of one. Thus the
remaining correction at $q_1$ is
\[
       \binom{Q+1}{3}-(Q+1)\frac{Q^2-Q}{2}+\frac{Q^3-Q}{3}=0 .
\]
Summing over $q$ gives the last formula since the $L_q$
partition the low coefficient space. Now apply
$Z(X_d,T)=\exp(\sum_{a\ge1}\#X_d(\FF_{p^a})T^a/a)$.
\end{proof}

For $d=4$ over $\FF_5$ all $3625$ pencils in $X_4(\FF_5)$
have value $25$: both $1$ and $5$ are gaps. Exactly $40$ pencils
have three cyclically permuted marks and are missed by searching
only through the quadratic extension.

\subsection*{Fields of definition of the two equations}
Let $K$ have characteristic $p>0$. Use a \emph{split} Segre quadric
and the graph of a degree-$d$ morphism over $K$, $d\ge3$.
Write $a_K,b_{d,K}$ for the minima using forms over $K$, still
testing the reduced support over $\overline K$. For a geometric
mark $(P,R)$ write $q(P,R)$ for the first power passing
\eqref{both}; a minimizing mark attains the geometric minimum.

\begin{thm}\label{descent}
If $K$ is perfect, then $a_K\ge d$ and
\[
 b_{d,K}=(d+1)\min\{q(P,R):(P,R)\text{ a }K\text{-rational mark}\}.
\]
If $K$ is perfect and $a_{\overline K}=d$, the following are equivalent:
$a_K=d$; there is a $K$-rational mark; there is a $K$-rational
minimizing mark; $b_{d,K}=b_{d,\overline K}$.
\end{thm}
\begin{proof}
The lower bound follows by base change. By the cone argument
of Theorem~\ref{general}, a degree-$d$ first surface is
geometrically integral and is the cone from the point of the graph
over $P$. Its vertex is unique: two vertices together with a
general point would span a plane on the surface. Hence $P$ is
Galois fixed. The fibre at $\phi(P)$ minus $P$ has unique support
$R$, also fixed. Perfection gives rationality of both points.
For this mark the coefficient argument of Theorem~\ref{general}
bounds the second degree below by $(d+1)q(P,R)$.

Conversely, even without perfection, suppose just $P$ is rational.
Project from the corresponding graph point in $K$-coordinates,
writing the parametrization as
$[\lambda A_0:\lambda A_1:\lambda A_2:B_0]$ as in
\eqref{identity}. The degree-$d$ plane equation of the projected
curve spans a one-dimensional kernel of substitution, hence
can be taken over $K$. Indeed over $\overline K$ it is the
equation of the degree-$d$ cone constructed for this mark.
For $m=dq(P,R)$ that construction gives a companion over
$\overline K$. In our coordinates it still satisfies
\eqref{identity}, by the ruling argument, with $c$ normalized to
one. Coefficient comparison is now a consistent linear system over
$K$, so it has a solution over $K$. Every such solution gives the
required support by \eqref{identity} on the rulings. This proves
the formula for perfect $K$.

For $d\ge4$, if there are exactly two marks and one is rational,
both are. In the three-mark case all values agree, by
Corollary~\ref{countmarks}. In the exceptional pure-power pencil
every diagonal mark is minimizing. This proves the equivalences
in these degrees.

For $d=3$ the only gap is $1$. Every mark gives $q=p$ if $p\ne3$.
If $p=3$, the test for $q=1$ is $[z]H=0$. It implies the pencil
meets $E=\langle u^3,v^3\rangle$ nontrivially: on the diagonal
the marked form is a cube, and off it we can subtract a multiple
of $uv^2$ from $h$. Conversely, a nonzero intersection is defined
over $K$ by linear algebra. Put one such cube at infinity; the
other polynomial can be written $T^3+aT^2+bT+c$. If $a=0$ the
diagonal mark there works. Otherwise $2aT+b=0$ gives a rational
point of index two, and the cube is a complement at this mark
with zero linear coefficient. Thus whenever the geometric value
is one it is attained rationally. Otherwise every mark has
value three. This proves the remaining equivalences.
\end{proof}

\begin{rem}\label{imperfect}
Over $K=\FF_p(t)$, $p\ge3$, take $d=p+1$ and the pencil
\[
 \langle u(v^p-tu^p),\ v^{p+1}+u^2v^{p-1}\rangle .
\]
The second form is nonzero at both roots of the first. Every
marked form lies in the span of $u^{p+1},u^pv,uv^p,v^{p+1}$,
and the pencil meets that span only in the first line. Its unique
mark has $P=[0:1]$ but $R=[1:t^{1/p}]$. The two optimal equations
descend by the sufficiency argument, although the mark does not.
A Galois-fixed point alone need not be rational over this field.
\end{rem}

\subsection*{The least extension degree}
For a pencil in $X_d(\FF_Q)$ let $i$ be the least positive
integer such that a presentation of degrees $(d,b_{d,\overline{\FF}_Q})$
exists over $\FF_{Q^i}$. Write $N_{i,q}(Q)$ for the number of
such pencils of geometric value $q$ and $N_i(Q)=\sum_q N_{i,q}(Q)$.
These are counts with the source parametrized, not counts up to
projectivity. Put $U=(Q^2-Q)/2$ and $V=Q^3-Q$.

\begin{thm}\label{extensions}
For $d\ge4$, $i=1,2$ or $3$. For $i>1$ the marks form just one
orbit of length $i$. The fields of presentation of first degree
$d$ among $\FF_{Q^a}$ are exactly those with $i\mid a$.
With $\epsilon={\bf1}_{d\text{ a power of }p}$ and
$\eta={\bf1}_{d=4,\ p>3}$ one has
\begin{align*}
 N_{2,q}(Q)&=(1-\epsilon)U{\bf1}_{q=q_0}
           +\tfrac{V}{2}(Q-2-\eta){\bf1}_{q=q_1},\\
 N_{3,q}(Q)&=\tfrac{\eta V}{3}{\bf1}_{q=q_1},\\
 N_{1,q}(Q)&=\#S_q(\FF_Q)-N_{2,q}(Q)-N_{3,q}(Q).
\end{align*}
If $q_0=q_1$ the indicated contributions are added.
\end{thm}
\begin{proof}
Use Theorem~\ref{descent} and the mark bound in
Corollary~\ref{countmarks}. The exceptional pencil has rational
marks. Otherwise a permutation without a fixed point on at most
three marks is a transposition or a three-cycle. Each conjugate
pair of repeated points gives one pure pair of value $q_0$ unless
it yields the exceptional pencil. The remaining $Q^2-Q-2$ choices
per pair have value $q_1$. Of these, exactly $\eta(Q+1)$ have a
third, necessarily rational, mark, one per possible additional
point. Multiplying the difference by $U$ gives the second term of
$N_{2,q}$. There are $V/3$ closed points of degree three on the
line; when $\eta=1$ each orbit supplies precisely one pencil.
\end{proof}

For $d=4$ over $\FF_5$ the $3625$ pencils have
$(N_1,N_2,N_3)=(3455,130,40)$. The last $170$ have $a_{\FF_5}>4$
although $a_{\overline{\FF}_5}=4$. This does not exclude a
presentation over $\FF_5$ of higher first degree.

\smallskip
\noindent\emph{Descent on a smooth minimum locus.}
Take $d=n+1\ge4$ with $n$ a power of $p$. Even the smooth
minimum locus described in Theorem~\ref{B} has
\[
                     \frac{(Q^2-Q)(Q^2-Q-1)}{2}
\]
rational pencils for which optimal equations do not descend to
$\FF_Q$. To see this, intersect the line of the pencil in the
projective three-space of the four monomials above with the
quadric of products $\lambda L^n$. No line on this quadric is
base-point-free: one factor would be fixed. The intersection
therefore has length two. Its geometric points correspond to
marks, all minimizing, since the $n$th power Frobenius is
bijective on geometric points. This is a statement about points,
not an identification of the scheme structures.

By Theorem~\ref{descent} descent fails exactly for a secant
through a conjugate pair. Write $\sigma$ for $Q$th power
Frobenius. The zero $R$ of $L$ and the zero $P$ of $\lambda$
must both be nonrational points of $\PP^1(\FF_{Q^2})$, since
a rational one gives a common factor. The only further restriction
is $P\ne\sigma R$: the supports of the two products must be
disjoint. There are $Q^2-Q$ choices of $R$ and $Q^2-Q-1$ choices
of $P$, including $P=R$. Each line is obtained twice, as claimed.
In particular failure of descent need not be supported on the
singular locus of a degree stratum.

\subsection*{Cubic pencils and rational space quartics}
This case is different: the repeated points are precisely the
critical points. To compare with the finite-geometry literature,
take the annihilator line of a pencil in the dual projective
space. It meets the tangent to the twisted cubic of evaluations
at $x$ exactly when the value and first-derivative functionals
are dependent on the pencil at $x$. Thus the quartic and the
line counts below overlap the orbit classifications
\cite[Lemma~3.4 and Proposition~6.2]{KPP} for $p>3$ and
\cite[Theorems~1.5--1.6 and Proposition~2.1]{KP} for $p=3$.
In characteristic two the nonsplit types (ii) and (vi) of
\cite[Theorems~17 and 19]{MP} contribute $U$ and $(Q-2)V/2$:
divide the numbers of rational maps by $V$ for the free action
on the target. Their sum recovers $N_2$ below. For even $Q\ge8$
compare also \cite[Theorem~4.8]{CP} with $h=1$. Our direct count
tracks the fields of the two equations; we do not claim a new
orbit classification.

\begin{thm}\label{cubics}
For $d=3$ every base-point-free pencil belongs to $X_3$.
One has $N_3=0$, $N_1=Q^4-N_2-N_4$, and
\[
\begin{array}{c|cc}
 & N_2&N_4\\\hline
 p=2& U(Q^2-Q-1)&0\\
 p=3& V(Q-3)/8& V(Q-1)/4\\
 p>3& U+V(Q-5)/8&V(Q-1)/4 .
\end{array}
\]
Again the permissible extension degrees are the multiples of $i$.
All pencils have $q=p$ except for $(Q+1)Q^2-Q$ pencils when
$p=3$, which have $q=1$ and $i=1$.
\end{thm}
\begin{proof}
For the total, let $B_j$ count ordered coprime pairs of binary
forms of degree $j$, allowing one entry zero at $j=0$. Factoring
out the gcd gives
$Q^{2j+2}-1=\sum_{l=0}^j\#\PP^l(\FF_Q) B_{j-l}$.
Multiplying generating series by $(1-T)(1-QT)$ gives
$B_j=|\mathrm{GL}_2(\FF_Q)|Q^{2j-2}$ for $j\ge1$.
For $p=3$ count the pencils meeting $E$ from
Theorem~\ref{descent}: each line in $E$ allows $Q^2$ choices
of complement modulo the line, by the monic form there. The
pencil $E$ itself has been counted $Q+1$ times.

For a basis $f,g$ take the Wronskian $W=fg'-f'g$ homogenized
to degree four. Its zeros are the repeated points; each determines
the residual point over the same field by division. The zero
Wronskian occurs only for the purely inseparable pencil in
characteristic three, which has rational marks. Otherwise the
zero divisor has degree four. Without a rational point the only
possibilities are an irreducible quartic, two distinct irreducible
quadratics, or one irreducible quadratic squared. This proves
the field assertion, including the case of two quadratic orbits.

In increasing monomial order let $p_{ab}$ be the minors of the
coefficient matrix and write $W=\sum w_j z^j$ in the affine chart.
Then
\[
 (w_0,\ldots,w_4)=(p_{01},2p_{02},3p_{03}+p_{12},2p_{13},p_{23}),
 \qquad p_{01}p_{23}-p_{02}p_{13}+p_{03}p_{12}=0.
\]
Normalize root-free (over $\FF_Q$) quartics to be monic, so this
fixes the Pl\"ucker scale. A common factor contributes its square
to $W$, hence squarefree quartics require no base-point correction.

In characteristic two $W$ is a square. For a monic irreducible
quadratic squared, $t=p_{03}$ is free and
$p_{02}p_{13}=t^2+w_2t+w_0w_4$ is nonzero since the right side
is the coefficientwise square of the irreducible quadratic,
evaluated at $t$. Of the $Q(Q-1)$ solutions exactly one has base
points: the quadratic times the full pencil of linear forms.
This proves the first row.

For odd $p$, an irreducible quadratic squared requires differential
order two at both points. Index two gives order one; index three
gives order two for $p>3$ and at least three for $p=3$, by local
expansion. Thus only for $p>3$ is there a contribution, one pencil
per pair, spanned by the two pure cubes.

For squarefree $W$ and $p$ odd the number of lifts is the number
of solutions of
\[
 -3t^2+w_2t+w_0w_4-w_1w_3/4=0 .
\]
For $p=3$ this is one if $w_2\ne0$ and zero otherwise: a solution
with $w_2=0$ forces $w_0w_4=w_1w_3$, making $W$ a product of
a linear form and a cube. For $p>3$ it is $1+\chi(I)$, where
$\chi$ is the quadratic character extended by zero and
$I=w_2^2-3w_1w_3+12w_0w_4$.

Order the roots $x_1,\ldots,x_4$ so that Frobenius acts by
$(12)(34)$ or $(1234)$, respectively. Put
\[
 A=(x_1-x_2)(x_3-x_4),\quad B=(x_1-x_3)(x_2-x_4),\quad x=A/B .
\]
Expansion gives $I=B^2(x^2-x+1)$, and $w_2=A+B$ in
characteristic three. In the first case Frobenius fixes $B,x$;
in the second it sends them to $-B,1-x$. Each possible $x$,
respectively $x\in\FF_Q\setminus\{0,1\}$ or $x^Q=1-x$,
occurs on exactly $V$ ordered tuples. Indeed a nonempty fibre
is a free transitive $\mathrm{PGL}_2(\FF_Q)$-set: the unique
projectivity matching the first three roots matches the fourth
by the cross-ratio and commutes with Frobenius by uniqueness.
It cannot send a nonrational root to infinity. The total numbers
of tuples are $8\binom U2=V(Q-2)$ and $Q^4-Q^2=VQ$, so no value
is missing. Each unordered set occurs eight or four times,
respectively, by the centralizer orders.

For $p=3$ exclude just $x=-1$ in each case. For $p>3$ the
character sum over $x$ in the first case is $-3$: the full
quadratic sum is $-1$ and two ones are removed. In the second
case put $x=1/2+s\tau$ with $s\in\FF_Q$ and $\tau^Q=-\tau\ne0$.
Both $B^2$ and $\tau^2$ are nonsquares in $\FF_Q$, so the sum is
$-\sum_s\chi(3/4+\tau^2s^2)=-1$. Here
$\sum_s\chi(s^2-c)=-1$ for $c\ne0$ follows by counting
$(s-y)(s+y)=c$. Multiplying the resulting lift sums by $V/8$
and $V/4$ and adding the double-root contribution proves the table.
\end{proof}

\begin{ex}\label{quarticexample}
Over $\FF_5$ take $(z^3+z+1)/(z^2+1)$. Up to sign its
Wronskian is $W=z^4+2z^2-2z+1$. Since
$(z^3-z+1)(z^{25}-z)\equiv1\bmod W$, it is irreducible.
Thus the first field for a $(3,20)$ presentation is $\FF_{625}$.
Of the $625$ pencils, $495,10,120$ first admit such a presentation
in degrees $1,2,4$, respectively.
\end{ex}

\subsection*{Zeta functions and arithmetic counting series}
For a fixed pencil over $\FF_Q$ the reduced scheme of minimizing
marks, when finite, has zeta function $\prod_O(1-T^{|O|})^{-1}$
over $\FF_Q$, one factor per Frobenius orbit. In particular for
$d\ge4$ and $i>1$ this is $(1-T^i)^{-1}$. For the exceptional
pencil the reduced mark scheme is $\PP^1$.

By contrast, define $\mathcal Z_i$ by reclassifying the pencils
over each new ground field:
\[
 \mathcal Z_i(T)=\exp\left(\sum_{a\ge1} N_i(p^a)T^a/a\right).
\]
Use the same convention for $\mathcal Z_{i,q}$. These are series
in $\mathbb Q[[T]]$, with constant term one. For a polynomial
count $P(x)=\sum c_jx^j$ the corresponding series is
$\prod_j(1-p^jT)^{-c_j}$ by formal logarithms. This evaluates all
the series for $d=3$ by Theorem~\ref{cubics}. For $d\ge4$,
Theorem~\ref{extensions} gives
\begin{align*}
 \mathcal Z_2^2&=
 \frac{(1-p^3T)^{2+\eta}(1-p^2T)^\epsilon}
 {(1-p^4T)(1-pT)^{1+\epsilon+\eta}},
 &\mathcal Z_3^3&=\left(\frac{1-pT}{1-p^3T}\right)^\eta,\\
 \mathcal Z_1&= Z(X_d,T)/(\mathcal Z_2\mathcal Z_3).
\end{align*}
For the refinement apply the polynomial rule to $N_{2,q},N_{3,q}$;
then $\mathcal Z_{1,q}=Z(S_q,T)/(\mathcal Z_{2,q}\mathcal Z_{3,q})$,
where Corollary~\ref{countmarks} gives
\[
 Z(S_q,T)=Z(L_q,p^3T) Z(L_q,p^2T)(1-pT)^{{\bf1}_{q=q_0}}
 \left(\frac{1-p^3T}{1-pT}\right)^{{\bf1}_{q=q_1}} .
\]
In particular $\mathcal Z_2$ is not rational: its square has a
simple pole at $p^{-4}$. The classes indexed by $i$ are not fixed
geometric strata; a conjugate pair becomes split after base change.

There is also a description using only zeta functions of fixed
constructible sets over $\FF_p$. For $d\ge4$ let $D_j$ be the
locus with exactly $j$ distinct geometric marks, $\widetilde D_j$
the same locus with one mark chosen, and $\widehat D_3$ the
three-mark locus with two ordered distinct marks chosen.
These are constructible by taking images of incidence products
off the diagonals and differences; take zeta functions by point
counts, equivalently by a locally closed partition. Then
\[
 \mathcal Z_2^2=\frac{Z(D_2,T)^2}{Z(\widetilde D_2,T)},\qquad
 \mathcal Z_3^3=\frac{Z(D_3,T)^3 Z(\widehat D_3,T)}
                        {Z(\widetilde D_3,T)^3}.
\]
Indeed, with $s$ fixed marks, $2-s$ on $D_2$ and
$3-3s+s(s-1)$ on $D_3$ give respectively two and three times
the indicator of no fixed mark. Restriction over $S_q$ gives the
same identities for the refined series.

For $d=3$ use the same notation $D_j$, and on $D_4$ let $E_j$
choose $j$ ordered distinct marks. Let $O$ choose an ordering of
the four roots modulo even permutations. This is a double cover:
on the squarefree locus the root scheme is finite \'etale, so
the ordering cover and its quotient by the alternating group are
finite \'etale as well. Suppress $T$ in the following identities:
\[
 \mathcal Z_4^4=
 \frac{Z(D_4)^4 Z(O\times_{D_4} E_1)}{Z(E_1)^2 Z(O)^2},\qquad
 (\mathcal Z_2\mathcal Z_4)^8=
 \left(\frac{Z(D_2)^2}{Z(\widetilde D_2)}\right)^4
 \frac{Z(D_4)^8 Z(E_2)^4}{Z(E_1)^8 Z(E_3)} .
\]
Indeed on $D_4$ write $o=1+\operatorname{sgn}(\sigma)$ for the
number of fixed orientations under Frobenius $\sigma$. Then
$(2-o)(2-s)$ is four exactly on four-cycles and zero otherwise.
Also $8-8s+4s(s-1)-s(s-1)(s-2)$ is eight for $s=0$ and zero for
$s=1,2,4$. Only $D_2$ and $D_4$ can contribute without a fixed
mark: a divisor of degree four with three support points has a
distinguished double point. This proves both identities.

\section{The hypersurface governing the jump}\label{normal}
Assume \eqref{range} for the rest of the paper. For the family
\eqref{H}, Theorem~\ref{A} leaves only the two possibilities
$q=p,p^2$ since $1$ is a gap and $p^2>c_0$. This also holds on
$X_d$ by Theorem~\ref{general}: $p\nmid d$, and $z^q\in\cA_H$
implies $H^q\in\cA_H$ by Frobenius. Both values occur.

\begin{lem}\label{density}
The set of primes in \eqref{range} has relative density $1/2$.
\end{lem}
\begin{proof}
Put $m=d-2$. The interval of allowed $p$ is
$[m^2-m-1,m^2-7]$. For large primes this forces $m=\lceil\sqrt p\rceil$.
The inequalities are equivalent to
$\sqrt{m^2-m-1}-(m-1)\le\{\sqrt p\}\le\sqrt{m^2-7}-(m-1)$,
whose endpoints tend to $1/2$ and $1$. Apply uniform distribution
of $\sqrt p$ modulo one \cite[Theorem~2.1]{BK} and squeeze by fixed
intervals. This varies $r$; no prime-values conjecture for fixed $r$
is involved.
\end{proof}

Put $s=d-4$, $l=s-r\ge1$, and $B=1+\sum_{i=2}^r x_i u^i$.
The integer $l$ is odd. We use the following equation:
\begin{equation}\label{f}
 f=[u^N] B^{1+d/r}-\frac{s+1}{2}\sum_{j=1}^{l}y_jy_{l+1-j}.
\end{equation}
Weights are $i$ on $x_i$ and $r+2+j$ on $y_j$.
All fractional powers below use the root with constant coefficient
one. For coefficients through $N<p$ their binomial coefficients
depend only on the exponent in the field, so $1/s=d/r$ may be
used to these orders.

\begin{prop}\label{split}
There is a triangular change of coordinates taking the ideal of
$\cD_p$ to $(U,V,f)$ in $\AAf^{d-3}$. The remaining $d-5$ variables
are the $x_i,y_j$ in \eqref{f}. In these coordinates the singular
scheme of the hypersurface has algebra
\begin{equation}\label{T}
 T=k[x_2,\ldots,x_r]/(v_{d+1},\ldots,v_{d+r-1}),\qquad
 v_i=[u^i]B^{d/r}.
\end{equation}
This is a graded Artinian complete intersection.
\end{prop}

\begin{proof}
We include the target $u^p K$, where $K=1+O(u^2)$, to be used in
Section~\ref{lifting}. Apply \eqref{gaps} with $z=u$ to this series.
Only $j=s,s+1$ can contribute. The tests are
$U=[u^{r+1}]KH^s$, $V=[u^{r+2}]KH^s$ and
$[u^N]KH^{s+1}$. The low coefficients of $KH^s$ through degree
$r$ define $B$; the triangular pivots up to degree $r+2$ are $s$.
Modulo $U,V$ write
\[
 L=(B/K)^{1/s},\qquad
 H=[L]_{\le d-2}+\sum_{j=1}^l y_j u^{r+2+j}.
\]
At $y=0$ the last test equals $-s[u^N]BL$: expand at $L$ and
use $2(d-1)>N$ and $\deg B[L]_{\le d-2}<N$.
The terms linear in $y$ vanish since $K[L]_{\le d-2}^s$ agrees with
$B$ through degree $d-2$. The constant-coefficient quadratic part in
$y$ is $\binom{s+1}{2}\sum y_jy_{l+1-j}$. All errors contain at least
two $y$ factors and have ordinary degree at least three, assigning
the coefficient of $u^i$ in $K$ weight $i$ and ordinary degree one.

For clarity, in increasing ordinary degree remove an error term
$c y_jM$ by the substitution
$y_{l+1-j}\mapsto y_{l+1-j}-cM/(s(s+1))$.
Here $M$ contains a $y$ and has the weight of the variable replaced,
so it uses only lower weights. New errors have higher ordinary degree
and still contain two $y$ factors. Weight $N$ forces termination,
and the substitutions preserve $y=0$. Division by $-s$ gives
\eqref{f} for $K=1$; for general $K$ the coefficient term is
$[u^N]B^{1+1/s}K^{-1/s}$.

The quadratic derivatives eliminate $y$. The other derivatives are
$(1+d/r)v_{N-i}$ and weighted Euler eliminates $f$. To check finite
length, put $D=[B^{d/r}]_{\le d}$. In the quotient,
\begin{equation}\label{diff}
                     rBD'-dB'D=0 .
\end{equation}
Indeed the left side vanishes modulo $u^{d+r-1}$ and its top term
cancels. At a geometric solution, a root of multiplicities $a,c$
in $B,D$ satisfies $rc=da$ in the field and hence as integers since
$dr<p$. Thus a nonconstant $B$ must be $(1-\lambda u)^r$, impossible
by the vanishing linear term. The only solution is zero, so these
$r-1$ equations form a regular sequence.
\end{proof}

\subsection*{Contact on coordinate and mixed directions}
For an arc, the contact order with an ideal is the minimum order of
its generators, or infinity if all vanish. It is the length of the
pullback quotient when finite. It is an order of contact, not an assertion of proper intersection in coefficient space. By Proposition~\ref{split}, before
elimination the three orders to compare are those of $U,V,f$.

For $2\le i\le r$, take
$H=[(1+tu^i)^{1/s}]_{\le d-2}$. The first two tests vanish, and the
third is exactly
\begin{equation}\label{ray}
 [u^N]H^{s+1}=
 \begin{cases}
 -s\binom{1+d/r}{N/i} t^{N/i},& i\mid N,\\
 0,&i\nmid N .
 \end{cases}
\end{equation}
Every indicated coefficient is nonzero: the numerator factors
$d+r-rj$ are nonzero integers of absolute value below $p$ for
$0\le j<N/2$, and the factorials are units. Thus both degree values on $X_d$ occur. On a line $x_i=c_it$, $y=0$
the answer is the least $j$ with
$[u^N](\sum c_i u^i)^j\ne0$. Generically on fixed support it is
the fewest summands from that support adding to $N$, by the same
nonvanishing applied to multinomial coefficients. An empty minimum
means infinite contact. Special choices can cancel.

\begin{ex}\label{cubic}
Let $(d,r,p)=(9,4,41)$ and put
$B=1+tu^2+\lambda t^2u^4$ with
$H=[B^{1/5}]_{\le7}$. Direct expansion gives
\[
 [u^{14}]H^6=-5t^7 R(\lambda),\qquad
 R(X)=6+9X+13X^2+20X^3\quad\text{over }\FF_{41}.
\]
At $\lambda=0$ this is $11t^7$.
The polynomial $-5R=(X-36)(23X^2+25X+35)$ has three simple
geometric roots, only one rational over $\FF_{41}$.
With $\lambda=36+t^a$ the contact is $7+a$ for every $a\ge1$;
at $\lambda=36$ it is infinite.
The tangent vector and the singular algebra of the ambient descent
locus are the same in all these tests. In particular, at $t\ne0$
the degree is $410$ on the constant exceptional direction and
$16810$ on the direction $\lambda=0$.
\end{ex}

\subsection*{Normalization of the minimum locus}
Assume \eqref{range} again. Here $p>d$ and
$p=(s-r)d+r(d-1)$, so the minimum is $p$.
Let $\widetilde Y\subset I_d$ impose $z^p\in\cA_H$.
The coordinate invariance above holds over arbitrary coefficient
rings, giving a well-defined closed subscheme. Its image is $Y$.
Locally on the marks choose the complementary form by setting one
of its two highest $z$-coefficients to zero, using $\lambda v^{d-1}$.
The other high coefficient is free. A unique shear kills $h_1$
since $p>d$. On coefficients $2,\ldots,d-2$ this is an invertible
triangular change with $h_1$ retained as a parameter. Both high
coefficients can be ignored in the test: adding $az^{d-1}+bz^d$
does not change the subalgebra, by the same unit argument.
Consequently the charts are open subsets of the product of
$\cD_p$ with the four smooth parameters consisting of the marks,
$h_1$ and the free high coefficient. Around any given marks one
can also choose the free parameter to be the value of $h$ at $P$
when $P\ne R$; in general one retains the open base-point-free condition.

By Proposition~\ref{split} the factor $\cD_p$ is a hypersurface
in $d-5\ge3$ variables with isolated critical point. It is integral:
two nonconstant weighted homogeneous factors would meet in dimension
at least one at the origin, and a repeated factor is likewise
impossible. It is normal by Serre's criterion. Thus the charts are
normal and irreducible. They meet over the open set of distinct
marks (one can always choose the high coefficient to avoid a base
point there). The product description gives dimension $d-2$ for
$\widetilde Y$ and four for its singular locus. The latter is
nonempty even over distinct marks, by taking the centered low
coefficients zero and choosing the high coefficient as above.

The projection $\widetilde Y\to Y$ is finite: it is proper and a
degree-$d$ map in characteristic $p>d$ is separable, with finitely
many ramification points. Every mark requires ramification at $R$.
As $d-2>4$, the general pencil in $Y$ has just one geometric mark.
At a mark with $P\ne R$ a tangent vector in a fibre must have
\[
       \delta\lambda\,L^{d-1}+(d-1)\lambda L^{d-2}\delta L
                       \in\Lambda .
\]
This form vanishes at $R$, so base-point-freeness makes it proportional
to $\lambda L^{d-1}$. Since $\lambda(R)\ne0$, first $\delta L$ and
then $\delta\lambda$ vanish projectively. The map is therefore
generically unramified, hence birational by generic uniqueness.
This proves the normalization assertion.

\begin{prop}\label{bad}
In the range \eqref{range}, $Y$ is nonnormal precisely at the images
of marks $P=R$ satisfying, in addition to the three membership tests,
\begin{equation}\label{extra}
             [z^{r+3}]H^s=[z^{N+1}]H^{s+1}=0.
\end{equation}
This locus has pure codimension three in $Y$. In particular $Y$
is regular in codimension one but fails Serre's condition $S_2$.
\end{prop}
\begin{proof}
At a closed point a finite birational normalization is an isomorphism
locally exactly when its scheme fibre is one reduced point. Indeed
in that case the unit generates the finite algebra by Nakayama.
If two \emph{minimizing} marks occur, their ramification points are distinct by
base-point-freeness. Put them at the coordinate points. The pencil is
\[
          \langle (v+a u)v^{d-1},(u+b v)u^{d-1}\rangle .
\]
At the first mark $H=1+bz$ and the first test is
$\binom{s}{r+1}b^{r+1}=0$, whence $b=0$ as $r+1\le s<p$.
The other gives $a=0$. Conversely the two pure powers have both
marks and satisfy \eqref{extra}. There is no third mark for the
pure powers: the map $z\mapsto z^d$ is separable and ramifies
only at zero and infinity. This proves nonnormality in Theorem~\ref{C}.

The qualification on the marks matters. For $(d,r,p)=(11,4,73)$
the pencil $\langle(v+u)v^{10},u^{11}\rangle$ has two marked fibres.
At the first, $H=1$; at the second, $H=1+z$ and
$[z^5]H^7=21\ne0$. In the coordinate $z=v/u$ the map is
$z^{10}(z+1)$ with derivative $z^9(11z+10)$, so the remaining
finite ramification point has index two and cannot give another
mark. Only the first mark minimizes.

Off the diagonal the tangent calculation above rules out a nonreduced
point of the fibre. On the diagonal, take $\lambda=L=v$.
There is just one possible projective tangent direction at fixed
pencil: $\delta\lambda=-(d-1)\delta L$ modulo $L$.
Move $L$ to $v-\epsilon u$ with $\epsilon^2=0$. The specified pencil
element stays fixed and the new series is $H(z+\epsilon)/H(\epsilon)$.
At a zero of $[z^m]H^j$ its derivative is $(m+1)[z^{m+1}]H^j$.
For the three tests in Proposition~\ref{split} the first derivative
is already zero and the other two give \eqref{extra}, since $p>N+1$.

For purity, use centered coordinates on the diagonal. Before the
quadratic changes in Proposition~\ref{split}, the first additional
test sets $y_1=0$, since the coefficient there is $s y_1$.
The triangular changes preserve this hyperplane: the smallest
$y$-weight cannot be changed by a product containing a $y$.
The equation $f$ restricts to a nonzero polynomial.
If $l=s-r\ge3$,
the remaining equation drops the pair $y_1,y_l$.
It is irreducible, since in the active $r-1+l-2\ge3$ variables
it still has an isolated critical point. In the original $y$ variables
it is independent of $y_l$ on $y_1=0$: there is no linear term and
the weights exclude any other product involving $y_l$.
The second extra coefficient contains $s(s+1)y_2y_l$ and its
coefficient of $y_l$ is exactly $s(s+1)y_2$ by the same expansion
at $[B^{1/s}]_{\le d-2}$ (the would-be linear term uses degree
$r+4\le d-2$). Thus it does not vanish identically on this hypersurface.

If $l=1$, the last two equations after $y_1=0$ are, up to nonzero
factors, the coefficients at $N,N+1$ of $B^{1+d/r}$ by the same
truncation as in Proposition~\ref{split}, since $2(d-1)>N+1$.
For $r\ge4$ the first is irreducible by isolation. The second contains
$x_3 x_2^{(N-2)/2}$ with nonzero coefficient by the binomial bounds after \eqref{ray} and
cannot be a multiple of the first since no variable has weight one.
For $r=3$, $d=8$, $p=29$, these coefficients have indices $12,13$.
Put $D=[B^{11/3}]_{\le11}$. As in \eqref{diff}, $3BD'-11B'D=0$.
For multiplicities $0\le a\le3$, $0\le c\le11$, the congruence
$3c=11a\bmod29$ forces equality over the integers (neither
$29$ nor $-29$ is possible). Hence $B=1$ by centering.

Thus the diagonal and the two extra equations cut pure codimension
three upstairs, preserved by finiteness. The calculation at closed points
suffices since both the nonnormal locus and the finite image of
the indicated closed set are closed. Outside their image $Y$
is normal and the normalization's singular locus has codimension
$d-6\ge2$. Serre's criterion gives the last assertion.
Writing $D_{\rm nn}$ for the nonnormal locus, we have set-theoretically
\[
 \operatorname{Sing}(Y)=D_{\rm nn}\cup
                 \nu(\operatorname{Sing}(\widetilde Y)).
\]
Indeed regular local rings are normal, and $\nu$ is an isomorphism
over the normal locus. Finiteness preserves dimension, giving
$\max\{d-5,4\}$ since $\dim Y=d-2$.
\end{proof}

\subsection*{The class of the normalization and rational descent}
The marked equations and the forgetful map are defined over
$\FF_p$. We use these models below: finiteness, birationality
and normality can be checked after extension to the algebraic
closure. Write $\mathbb L=[\AAf^1]$ in the Grothendieck ring
$K_0(\operatorname{Var}_{\FF_p})$ of varieties, with multiplication
given by products and $[V]=[Z]+[V\setminus Z]$ for a closed
subvariety $Z$. We always take reduced structures in this ring.

\newpage
\begin{cor}[The arithmetic of the minimum locus]\label{normcount}
Under \eqref{range} one has
\begin{equation}\label{classnorm}
 [\widetilde Y]=\mathbb L^3(\mathbb L+1)[\cD_p],
 \qquad [Y]=[\widetilde Y]-\mathbb L .
\end{equation}
For a perfect extension $K/\FF_p$, a pencil $y\in Y(K)$ admits
a presentation of degrees $(d,(d+1)p)$ over $K$ if and only if
$\nu^{-1}(y)$ has a $K$-point. Failure occurs precisely for pencils
spanned geometrically by two pure $d$th powers whose lines are
interchanged by Galois. For every power $Q$ of $p$,
\[
 \#\bigl(Y(\FF_Q)\setminus\nu(\widetilde Y(\FF_Q))\bigr)
       =\frac{Q^2-Q}{2},\qquad
 \#\widetilde Y(\FF_Q)-\#Y(\FF_Q)=Q .
\]
In particular $Z(\widetilde Y,T)/Z(Y,T)=(1-pT)^{-1}$ over $\FF_p$.
\end{cor}

\begin{proof}
First project to the ordered pair $(P,R)$. In the charts above,
the centered low coefficients range over $\cD_p$ and $h_1$
is free. The remaining high coefficient is unrestricted on the
diagonal; off the diagonal it omits one value, since $h(P)\ne0$.
Indeed changing the complementary form in the free direction
changes its value at $P$ by a unit there, so translation takes
the excluded section to zero. These descriptions are Zariski local on
the two parts of the base. They give
\[
 [\widetilde Y]=[\cD_p]\mathbb L\big((1+\mathbb L)\mathbb L
             +(\mathbb L+\mathbb L^2)(\mathbb L-1)\big).
\]

Let $D\subset Y$ be the locus of two minimizing marks. By the
proof of Proposition~\ref{bad} these are just the pencils
$\langle L^d,M^d\rangle$ for independent linear forms $L,M$.
We identify $D$ with the unordered pairs of distinct points of
$\PP^1$. Here is a scheme argument on reduced loci. For a geometric pencil
$\Lambda$ consider the map
\[
 k[\partial_u,\partial_v]_2\longrightarrow
 \operatorname{Hom}(\Lambda,k[u,v]_{d-2}),\qquad
                         A\longmapsto (h\mapsto A h).
\]
Its kernel is nonzero precisely on $D$. Indeed, after a geometric
coordinate change a nonzero quadratic operator is proportional
to $\partial_u\partial_v$ or $\partial_u^2$. Since $p>d$, their
kernels on degree-$d$ forms are respectively
$\langle u^d,v^d\rangle$ and $\langle v^d,uv^{d-1}\rangle$;
the second has a base point. On the first pencil the space of
annihilating operators is a line. Thus $D$ is closed and this
kernel line varies regularly on $D$. Its two roots in the space
of linear forms are $[L],[M]$, since $A L^d=d(d-1)A(L)L^{d-2}$,
where $A(L)$ evaluates the symbol at the coefficients of $L$.
The inverse sends the unordered pair to the span of the two
powers: the span map on ordered pairs is regular and symmetric,
so factors through the quotient. The reduced preimage of $D$
is the ordered-pair space, since the mark selects one root and
the other is recovered by division. Consequently
\[
 [D]=[\PP^2]-[\PP^1]=\mathbb L^2,\qquad
 [\nu^{-1}(D)]=[\PP^1]^2-[\PP^1]=\mathbb L^2+\mathbb L .
\]

It remains to compare the complements. A bijection on geometric
points alone would not suffice for this step. At any point of
$Y\setminus D$, with possibly imperfect residue field $E$, the
unique minimizing mark is defined over $E$. Indeed $R$ is a zero
of the nonzero Wronskian of the pencil, a binary form of degree
$2d-2<p$ by \eqref{range}. All its geometric roots are separable
over $E$, and dividing the member vanishing at $R$ by $L^{d-1}$
recovers $P$ over $E(R)$. Uniqueness now gives rationality.
Thus the finite map on the complements is an isomorphism on
residue fields. After reduction it is piecewise an isomorphism:
on each irreducible component, away from the others, it induces
an equality of function fields, hence is an isomorphism over a
dense open. Apply Noetherian induction to the reduced inverse
image of the remainder. This proves \eqref{classnorm} in the
ordinary Grothendieck ring.

Finally use Theorem~\ref{descent}. A point of the fibre specifies
a minimizing mark. On $D$ such a mark is rational precisely when
the pair splits. Over $\FF_Q$ there are $\binom{Q+1}{2}$ split
pairs and $(Q^2-Q)/2$ conjugate pairs; the latter split over
$\FF_{Q^2}$. Each split pair contributes $+1$ to the difference
of point counts and each conjugate pair contributes $-1$.
Every other fibre contributes zero. Taking the exponential of
$\sum_{j\ge1}p^jT^j/j$ proves the zeta identity.
\end{proof}

For $(d,p)=(9,41)$ the two counts of pairs are $861$ and $820$.
On the latter pencils there is no presentation with first degree
nine over $\FF_{41}$, regardless of the degree allowed for the
second equation. Over $\FF_{41^2}$ the degrees $(9,410)$ suffice.

\section{The conductor and the completed local rings}\label{conductor}
Assume \eqref{range}. We write $\mathfrak c(A,B)=\{b\in B:bB\subset A\}$
for the conductor of a finite birational extension. This is an
ideal in both rings. We work at closed points and complete.
The completion of the finite normalization algebra is the product
over the marks, with factors the completed local rings upstairs.
The image ring embeds in this product by flatness. Conductors
commute with completion, for one may test multiplication on a
finite set of module generators. The formulas below specify the
ideal and the quotient, including their nilpotents.

\subsection*{One branch}
Consider first a diagonal mark, and use the image of this one
completed branch, even if a second mark exists. Set $m=r+1$.
In an affine coordinate $z$ let the marked form be
\[
   g=(z-c-t)^{d-1}(z-c+(d-1)t).
\]
Thus the repeated root is $c+t$ and the other is $c-(d-1)t$.
We center the special point at $c=t=0$. Write the other generator
as $h=1+\sum_{j=1}^{d-1} h_j z^j$, using a pencil chart with
the coefficient of $z^d$ in $h$ zero. Let $D$ be the power
series ring in $c$ and the deviations of the $h_j$ from their
special values. Write
\[
 U=[z^{m}]h(z+c+t)^s,\quad V=[z^{m+1}]h(z+c+t)^s,\quad
 W=[z^{N}]h(z+c+t)^{s+1}.
\]
The omitted normalization factors are units. For any series $F$
write $F_j=[t^j]F$. Put
\[
 E=D/(U_0,V_0,W_0,V_1,W_1),\qquad B=D[[t]]/(U,V,W).
\]

\begin{thm}\label{one}
For this branch the image ring $A\subset B$ and its conductor $C$
are given by
\[
 A=\operatorname{im}(D[[t^2,t^3]]\longrightarrow B),
 \qquad C=(t^2,V_1,W_1)B .
\]
In particular
\[
     A/C=E,\qquad B/C=E[t]/t^2,\qquad
     A=B\times_{E[t]/t^2}E .
\]
If $E\ne0$ is regular, the completed inclusion is
\[
 k[[\mathbf w,u,v,t^2,t^3,tu,tv]]
       \ \subset\ k[[\mathbf w,u,v,t]],
             \qquad |\mathbf w|=d-5.
\]
At a single off-diagonal mark the normalization is an isomorphism.
\end{thm}
\begin{proof}
Before imposing the tests the pencil coordinates are $h$ and
$g-g(0)h$. The latter has no term linear in $t$.
In the three coefficients of degrees $d-1,d-2,d-3$ the linear
parts in $c,t^2,t^3$ are respectively $-d c$,
$-\binom d2 t^2$, $2\binom d3 t^3$. Indeed $g(0)$ has no linear
part in the cusp ring. These coefficients generate the complete
subring with $D$ by the formal inverse theorem, treating $t^2,t^3$
as independent before imposing the cusp relation. This proves
the image assertion after quotienting as well.

Modulo $D[[t^2,t^3]]$ one retains just the coefficient of $t$.
Multiplying the tests by arbitrary series kills precisely
$(U_0,V_0,W_0,U_1,V_1,W_1)$ in this coefficient, and
$U_1=(m+1)V_0$. Thus $B/A$ is the $A$-module $E$, via constant
terms. Equivalently $A$ is the inverse image of the constants in
$E[t]/t^2$. The constants contain no nonzero ideal of the latter
ring, so the kernel of $B\to E[t]/t^2$ is the conductor.
In $B$, $V_0=-tV_1\bmod t^2$ and similarly for $W_0,U_0$,
which gives the stated generators.

The five equations in $D$ are the three original tests and the
two extra ones in \eqref{extra}, up to units. They form a regular
sequence wherever their joint locus is nonempty by
Proposition~\ref{bad} (the section $t=0$ accounts for one of
the three extra conditions). If $E\ne0$ is regular, use these five
functions and parameters $\mathbf w$ of $E$ as coordinates in
$D$. Eliminate the first three with $U,V,W$, taking
$u=V_1$, $v=W_1$. The inverse image formula now gives the displayed
analytic type. The last assertion follows from the fibre test
in Proposition~\ref{bad}.
In particular the simplified presentation for regular $E$ does not apply when
$E$ is nonreduced; the fibre product description still applies.
\end{proof}

\subsection*{Structure of the diagonal scheme}
The singularities of the ring $E$ are not accounted for by
the cusp parameter. We describe them after removing three smooth
parameters (the repeated point, the shear and the free high
coefficient). In centered coordinates the first two original tests
and the first extra test eliminate the pivots and set the raw
variable $y_1$ of Proposition~\ref{split} to zero. The two remaining
equations, denoted $F,G$, are the coefficients of $H^{s+1}$ at
$N,N+1$. Terms of $H$ in degrees $d-1,d$ can be dropped here:
their contributions multiply coefficients of $H^s$ at
$r+1,r+2,r+3$, all zero.
For scheme invariance one can compute the change of all five
coefficients. Under $z'=z/(1+cz)$ and $\widehat H(z')=H(z)/(1+cz)^d$,
\[
 [(z')^n]\widehat H^j=[z^n](1+cz)^{n-1-dj}H^j.
\]
Indeed substitute $z=z'/(1-cz')$ on the left and compare each
monomial of $H^j$ by the binomial theorem. For $j=s$ and
$n=r+1,r+2,r+3$ the exponents are $-p,1-p,2-p$; for $j=s+1$
and $n=N,N+1$ they are $-p,1-p$. All indices are below $p$.
Writing $U,V,W$ for the three original tests and $U',W'$ for
the two extra ones in \eqref{extra}, the new list is therefore
\[
 U,\quad V+cU,\quad W,\quad U'+2cV+c^2U,\quad W'+cW .
\]
This triangular change is invertible over arbitrary $k$-algebras;
rescaling the parameter merely multiplies each test by a unit.

\begin{prop}\label{diagonalmodel}
The transverse scheme $F=G=0$ has dimension $d-8$.
For $d=8$ its length is $26$. For $d=9$ it is a reduced curve with
eleven geometric branches at the origin. For $d\ge10$ it is normal.
Its singular set is the origin if $l=1$, and the $y_l$-axis if
$l\ge3$. The Jacobian singular subscheme is nonreduced at
every point of this set.
\end{prop}

\begin{proof}
In this proof $B$ again denotes the polynomial of \eqref{f}.
Use the raw coordinates $H=[B^{1/s}]_{\le d-2}+
\sum_{j=2}^l y_j z^{r+2+j}$. At $y=0$ both equations are $-s$
times the corresponding coefficients of $B^{1+d/r}$ and neither
has a term linear in $y$, by truncation as in Proposition~\ref{split}.
For $G$ this uses $N+1-(r+4)=d-2$.
By Proposition~\ref{split}, the critical set of $F$ on $y_1=0$
is just the origin for $l=1$, and the $y_l$-axis for $l\ge3$.
Indeed the triangular changes fix $y_1$ and preserve that axis:
every correction uses a lower-weight $y$. Restriction removes
the partner of $y_l$ from the quadratic form and leaves a
nondegenerate pairing on $y_2,\ldots,y_{l-1}$. Both equations
vanish on the stated set by weights.

Elsewhere $dF\ne0$, so singularity requires $dG=\lambda\,dF$.
For $l\ge3$ differentiate first in $y_l$, then down to $y_2$.
Modulo $(y_2,\ldots,y_{l+1-j})$ one has
\[
 G_{y_j}=s(s+1)y_{l+2-j},\qquad F_{y_j}=0.
\]
There is no pure $x$ term, and the weight of $G_{y_j}$ is
exactly that of $y_{l+2-j}$, one more than that of $F_{y_j}$.
Thus $y=0$ by induction. In either case we may assume $x\ne0$.

Put $V=B^{d/r}=\sum v_i z^i$, $D=(1-\lambda z)V$,
$D_i=[z^i]D$, and $P=[D]_{\le d+1}$. The $x_i$-derivatives
of $G-\lambda F$ are $-s(1+d/r)D_{N+1-i}$ for $2\le i\le r$.
Hence $D_{d+2}=\cdots=D_{N-1}=0$. Since $[z^{N+1}]BD=0$
and $B_1=0$, also $D_{N+1}=0$. Therefore
\[
                     D-P=D_Nz^N+O(z^{N+2}).
\]
Define
\[
 \mathcal L(T)=B(1-\lambda z)T'
       -\big((d/r)(1-\lambda z)B'-\lambda B\big)T.
\]
We have $\mathcal L(D)=0$ and $\deg\mathcal L(P)\le N-1$:
the possible coefficient at $N$ is
$\lambda x_r P_{d+1}(-(d+1)+d+1)=0$, where $P_{d+1}=[z^{d+1}]P$.
As $B_1=0$,
\[
 \mathcal L(D-P)=ND_Nz^{N-1}+\lambda(1-N)D_Nz^N+O(z^{N+1}).
\]
For $\lambda\ne0$, comparison in degree $N$ gives $D_N=0$.
For $\lambda=0$ only the last partial of $F$ can be nonzero,
so weighted Euler on $F=0$ gives $r x_r v_{d+1}=0$.
But $0=[z^N]BV=v_N+x_r v_{d+1}$, again giving $D_N=0$.
Thus $\mathcal L(P)=O(z^{N+1})$ and the degree bound gives
$\mathcal L(P)=0$ identically.

Since $x\ne0$, choose a root of $B$ with multiplicity $a$.
It has $1\le a<r$, as a pure $r$th power with constant term
one and zero linear term would be constant. Write $c$ for its
multiplicity in $P$, and $\delta$ for its multiplicity in
$1-\lambda z$. Taking residues of
$P'/P=(d/r)B'/B-\lambda/(1-\lambda z)$ gives $rc=da+r\delta$
in $k$, including at a shared root. As $0\le c\le d+1$,
\[
 |rc-da-r\delta|\le\max\{r(d+1)-d,d(r-1)+r\}<dr<p .
\]
The equality is integral, contradicting $\gcd(d,r)=1$ and
$1\le a<r$. This determines the singular set.

In fact, let $J$ be generated by $F,G$ and the maximal Jacobian
minors, and put $\mathfrak a=(y_2,\ldots,y_{l-1})$, zero for $l=1$.
Writing $(x)=(x_2,\ldots,x_r)$, we have
\[
 J\subset (x)^2+\mathfrak a \ \subsetneq\ (x)+\mathfrak a=\sqrt J .
\]
Indeed the pure $x$ terms have order at least three since $N>2r$.
All remaining terms contain at least two factors from the $y$ variables, and $F$ does
not involve $y_l$ by weights. Thus all first derivatives of $F$
are in $(x)^2+\mathfrak a$, and both equations are as well
($G$ has no pure $y_l$ term). Modulo $(x)^2+\mathfrak a$, the class of $x_2$ is nonzero
after localization at any point of the support.

The dimension follows from the regular sequence. At $d=8$ the
weighted complete intersection length is $12\cdot13/(2\cdot3)=26$.
For $d=9$, $r=4$, the curve is generically smooth, hence reduced.
The Hilbert series gives the sum of reciprocal stabilizer orders
as $14\cdot15/(2\cdot3\cdot4)=35/4$, as in the orbit count of
Section~\ref{polar}. On $x_3=0$ there are three orbits of order-two
stabilizer by Corollary~\ref{directions}, and the $x_4$-axis of
stabilizer order four. The $x_3$-axis does not occur by the
nonzero coefficient of $x_3^5$ in $G$. The other seven orbits
are free. The closures are monomial curves, each unibranch at zero.
For $d\ge10$ the complete intersection has dimension $d-8$
and satisfies $S_2$. The singular set has dimension at most one,
and for $d=10$ the axis case would require $r=3,p=57$.
Thus it has codimension at least two, giving $R_1$, so the scheme
is normal by Serre's criterion \cite[Tag 031S]{Stacks}.
\end{proof}

\subsection*{Two branches}
At $\langle u^d,v^d\rangle$ remove two formally smooth variables
from source translations. All lengths in the next theorem are on
this transverse slice. Use $t,w$ for the two cusp parameters,
$B_t,B_w$ for the completed normalized branches and $A_t,A_w$
for their images, with individual conductors $C_t,C_w$. Write
$A$ for the completed image of the union.

\begin{thm}\label{double}
With $m=r+1$, the completed local ring is
$A=A_t\times_Q A_w$, where the branch intersection ring is
\[
 Q=\frac{k[[t^2,t^3,w^2,w^3]]}
 {(t^m,w^m,t^2w^{m+1},t^3w^{m+1},w^2t^{m+1},w^3t^{m+1})}.
\]
It has length $r^2+2$. In contrast the off-diagonal fibre product
of the two normalized branches over the image has ring
$k[[t,w]]/(t^m,w^m)$ of length $(r+1)^2$.
Write $\pi_i:A_i\to Q$ for restriction. Then the full conductor
is $C_t^*\times C_w^*$, where
\begin{equation}\label{kernelpair}
 C_i^*=\ker\big(C_i\longrightarrow Q^2,\quad
            b\longmapsto(\pi_i b,\pi_i(ib))\big),\qquad i=t,w.
\end{equation}
The branch quotients $C_i/C_i^*$ have length $r(r-1)+4$.
For the conductor subscheme downstairs there is a surjection
\begin{equation}\label{embedded}
 A/(C_t^*\times C_w^*)\ \longrightarrow\
           (A_t/C_t)\times_k(A_w/C_w)
\end{equation}
with nilpotent kernel of length $(r-1)^2+6$.
In the completed cusp ring before the tests, the ideal of either
tested branch has nine minimal generators, given in \eqref{nine}.
\end{thm}

\begin{proof}
Put $\kappa_j=(-1)^j(1-j)\binom dj$, the coefficients of
$(1-z)^{d-1}(1+(d-1)z)$. Choose a monomial with scalar coefficient
$P$ satisfying $P(\kappa_2 t^2,\kappa_3 t^3)=\kappa_d t^d$;
$\kappa_2,\kappa_3$ are units and $d\ge8$.
Take the two generators in the form
\begin{align*}
  F&=v^d+\sum_{j=2}^{d-1} X_j u^jv^{d-j}+P(X_2,X_3)u^d,\\
  G&=u^d+\sum_{j=2}^{d-1} Y_j v^ju^{d-j}+P(Y_2,Y_3)v^d .
\end{align*}
Let $g_{\xi,\eta}$ substitute $(u+\xi v,v+\eta u)$ for $(u,v)$.
Use the single ambient map
\[
  (\xi,\eta,X,Y)\longmapsto g_{\xi,\eta}\langle F(X),G(Y)\rangle .
\]
In the Grassmannian chart of the two pure powers its tangent
matrix is, up to ordering, $\operatorname{diag}(d,d,I,I)$:
the shears supply the two missing coefficients and $P$ has no
linear term. The formal inverse theorem applies. The two shear
parameters run along the orbit: the diagonal torus in $\mathrm{PGL}_2$
stabilizes the pencil, and these two tangents are independent.

Before testing, set $X_j=\kappa_jt^j$ with $Y$ free.
Then $F=(v-tu)^{d-1}(v+(d-1)tu)$. Apply the same $g_{\xi,\eta}$
to the pencil and its marked factors. The directions $\xi,\eta,Y$
are independent after projection; the remaining direction
$\partial_t$ is invisible below but moves the repeated factor by
$-u$ upstairs. These $d+1$ directions give an isomorphism of
tangent spaces to the smooth incidence, hence formal coordinates.
At the other mark set $Y_j=\kappa_jw^j$ and leave $X$ free,
using the very same ambient transformation.

The tests are invariant over local Artin rings. Thus both completed
maps are obtained by adjoining $\xi,\eta$ to the maps on the slice.
Kernels and their intersections extend coefficient by coefficient.
Finiteness of the normalization, exactness of completion and the
two points over this pencil identify the completed image ideal
with the intersection of the two kernels. This proves the product
assertion before setting $\xi=\eta=0$; the closed slice need not
be flat. The completed normalized rings are normal domains by
excellence, hence so are their slice factors (take constants in
the two power series variables). On the first slice $t\ne0$, as
setting $Y=0$ leaves $t$ free, and $t=t^3/t^2$ in the fraction
field of the image (use $X_2,X_3$). This checks birationality on the slice;
likewise for $w$.

The exact sequence for two ideals gives the fibre product
over the quotient by their sum. Before testing, the two image
ideals belong to the separate $X$ and $Y$ blocks. Indeed the
first substitution generates precisely $k[[t^2,t^3]]$ in its
block, since $\kappa_2,\kappa_3$ are units. Thus the common
quotient before testing is $M=k[[t^2,t^3,w^2,w^3]]$.

On the first chart put $D=k[[Y_2,\ldots,Y_{d-1}]]$,
$h(z)=G(1,z)$ and $c=0$ in the tests of Theorem~\ref{one}.
We retain the coefficient of $z^d$ in $h$ throughout the moving
calculation. The sequence
$U_0,V_0,W_0,V_1,W_1$ in $D$ is regular. Indeed
$U_0,V_0,V_1$ eliminate the coefficients at $m,m+1,m+2$,
respectively, with unit pivots. After this elimination the two
remaining equations are those of the purity argument in
Proposition~\ref{bad}, with the high coefficient free.
In fact $P(Y_2,Y_3)z^d$ changes $W_0,W_1$ only by
$(s+1)PU_0,(N+1)(s+1)PV_0$ respectively, since $N+1<2d$.
Thus the ideal has height five in the regular ring $D$.

\smallskip
\noindent\emph{The contraction.}
Write $x=t^2,y=t^3$ and $R=D[[t^2,t^3]]$. In $R$ set
\[
 u_*=U-(m+1)tV,\quad a=V_1,\quad b=W_1,\quad
 v_*=V-ta,\quad z_*=W-tb .
\]
Here $U_1=(m+1)V_0$. We claim that the ideal
$(U,V,W)D[[t]]\cap R$ has the following \emph{minimal} generators:
\begin{equation}\label{nine}
\begin{gathered}
 u_*,\quad xv_*+ya,\quad yv_*+x^2a,\quad xz_*+yb,\quad yz_*+x^2b,\\
 v_*^2-xa^2,\quad v_*z_*-xab,\quad z_*^2-xb^2,\quad bv_*-az_* .
\end{gathered}
\end{equation}

First treat $u_*,v_*,z_*,a,b$ as independent variables and
let $R_0$ be the power series ring in these variables and $x,y$
modulo $y^2-x^3$. Compute the kernel of
\[
 R_0\longrightarrow k[[a,b,t]],\qquad
 (u_*,v_*,z_*,x,y)\longmapsto (0,-ta,-tb,t^2,t^3).
\]
All nine elements vanish. Modulo them, reduce products in
$v_*,z_*$ first, then remove their products with $x,y$, and
use $y^2=x^3$. The substitutions do not decrease total order,
so the same reduction works for series. The result has the form
\[
 P_0(x,a,b)+yP_1(x,a,b)+v_*L(a,b)+z_*K(a,b).
\]
Even powers, odd powers at least three, and the linear coefficient
of $t$ force $P_0=P_1=0$ and $aL+bK=0$. The last relation is
generated by $(b,-a)$. This proves generation. Modulo $u_*$ the
eight initial quadrics are independent even modulo $y^2$.
Together with the linear generator this proves minimality.

Lift the five actual series arbitrarily to $D[[x,y]]$.
Modulo $x,y$ the lifts reduce to $U_0,V_0,W_0,V_1,W_1$ in that
order, so $x,y,u_*,v_*,z_*,a,b$ is a regular sequence there. The map from the regular seven-variable power
series ring is flat by miracle flatness \cite[Tag 00R4]{Stacks}:
the target is regular and the closed fibre has codimension seven.
Base change by the cusp equation gives a flat local map $R_0\to R$.
Adjoining $T$ with $T^2=x,T^3=y$ is finite and commutes with
this base change, giving $D[[t]]$ on the actual chart. Imposing
$u_*=v_*+Ta=z_*+Tb=0$ gives precisely the three moving tests.
Flatness therefore extends the universal kernel to the desired
contraction. Its minimal number of generators is unchanged,
by tensoring the ideal and then reducing modulo the maximal ideal.
This argument precedes restriction to the other branch.

\smallskip
\noindent\emph{The two intersections.}
On restricting $Y_j=\kappa_j w^j$ one has
\[
\begin{gathered}
 U=\alpha w^m+O(tw^{m+1}),\quad
 V=\beta w^{m+1}+O(tw^{m+2}),\quad W\in(w^N),\\
 \alpha=\binom{s}{m}d^m,\qquad
 \beta=\alpha\,\frac{m(2-d)}{m+1}.
\end{gathered}
\]
Here $\alpha,\beta$ are nonzero. Indeed, with $x=wz$,
expand $(1-x)^{ds}(1+dx/(1-x))^s$ at degrees $m,m+1$,
using $ds=p+r$. Terms of index at most $r$ contribute zero,
and the translation $z\mapsto z+t$ gives the higher terms shown.
In the full power series ring the two sets of tests therefore
give $(w^m,t^m)$, proving the normalized coincidence assertion.

In $M$ the image of $u_*$ is $w^m$ times a unit. Indeed each
term of $U$ and $tV$ of $t$-order $j$ has $w$-order at least
$m+j$, and their linear terms cancel in $u_*$. Modulo $(w^m)$
in $M$ one has
\[
 v_*=\beta w^{m+1},\qquad a=b=z_*=0.
\]
Here $w^{m+1}$ need not vanish, as $w\notin M$, but all powers
from $m+2$ on vanish. Thus \eqref{nine} restricts exactly to
$(w^m,t^2w^{m+1},t^3w^{m+1})$. Adding the symmetric restriction
gives $Q$. Its basis consists of products with both exponents
in $\{0,2,\ldots,m-1\}$ together with $t^{m+1},w^{m+1}$.

Multiplication by the two idempotents of $B_t\times B_w$ forces
the conductor to split. Each $B_i$ is generated by $1,i$ over
$A_i$, giving \eqref{kernelpair}. To compute the first rank, use
$C_t=(t^2,V_1,W_1)B_t$. In $Q$ the restrictions of $V_1,W_1$
vanish by their $w$-orders, at least $m+2$. From the relations
$V=W=0$ in $B_t$ one obtains
\[
              \pi_t(tV_1)=-\beta w^{m+1},\qquad
              \pi_t(tW_1)=0 :
\]
indeed $tV_1$ descends as $-V_0-\sum_{j\ge2}t^jV_j$,
and likewise for $W$.
Let
$\psi:Q\to k[[t,w]]/(t^m,w^m)$ be the natural map. Its kernel
$K=\langle t^{m+1},w^{m+1}\rangle_k$ is killed by $\mathfrak m_Q$.
The image of $\psi$ has basis $t^iw^j$ with
$i,j\in\{0,2,\ldots,m-1\}$; it is not the whole target. For $u\in C_t$ we have
$\psi\pi_t(tu)=t\psi\pi_t(u)$: both restrictions factor through
the common quotient $k[[t,w]]/(t^m,w^m)$ of the normalized charts,
where $t$ is available.
This is not multiplication by an element $t$ of $Q$.
Modulo $K\oplus K$ the paired image for $C_t$ is the graph of
multiplication by $t$ on the span of $t^iw^j$ with
$2\le i\le m-1$, $j\in\{0,2,\ldots,m-1\}$. Indeed $V_1,W_1$
vanish after applying $\psi$, and $Y_2,Y_3$ supply $w^2,w^3$ up
to units. The four elements $t^{m+1},t^m,tV_1,V_1$ give a basis
of $K\oplus K$ in the paired image by the displayed restrictions.
The rank is therefore $(m-2)(m-1)+4=r(r-1)+4$.

Finally $\pi_t(C_t)+\pi_w(C_w)=\mathfrak m_Q$ since these images
contain $t^2,t^3$ and $w^2,w^3$, respectively. Thus two classes
modulo the individual conductors with equal residue can be made
to agree in $Q$, proving surjectivity in \eqref{embedded}.
Its kernel is the kernel of the difference map from the two
$C_i/C_i^*$ onto $\mathfrak m_Q$, of length
$2(r(r-1)+4)-(r^2+1)=(r-1)^2+6$. This finite-length ideal lies
in the maximal ideal, hence is nilpotent.
This kernel need not be the whole nilradical: for $d=8$ the
individual conductor quotients already have nilpotents by
Proposition~\ref{diagonalmodel}.
\end{proof}

For $d=9,p=41$, the two intersection lengths are respectively
$18$ and $25$, and the nilpotent kernel has length $15$.
Thus replacing the two branches by their separate conductor
schemes and identifying just the closed points loses information.

\begin{cor}\label{depth}
Under \eqref{range} the depth of $Y$ at a closed point is $d-2$
on the normal locus, $d-4$ at a nonnormal point with one minimizing
mark, and $3$ at a point with two minimizing marks.
On the transverse slice of Theorem~\ref{double}, set $m=r+1$.
Let $R$ be the source ring of \eqref{embedded}, $\mathfrak n$ its
maximal ideal, and $I$ the kernel. Then
\[
 I=H^0_{\mathfrak n}(R),\qquad
 \dim_k\operatorname{Soc}(R)=\dim_k(I/\mathfrak n I)=10 .
\]
The two filtrations are given by
\[
 \dim_k I^j=\max\{m-2j,0\}^2 \quad(j\ge2),
 \qquad \min\{j\ge1:I^j=0\}=\lceil m/2\rceil,\]
\[
 \sum_{j\ge0}\dim_k(\mathfrak n^j I/\mathfrak n^{j+1} I)z^j
 =6+\left(\sum_{a=0}^{m-3}z^{\lfloor a/2\rfloor}\right)^2.
\]
\end{cor}
\begin{proof}
Completion preserves depth. The normalization is locally a complete
intersection of dimension $d-2$. At a nonnormal point with one
minimizing mark, Theorem~\ref{one} gives
$0\to A\to B\to E\to0$, where $E$ is a complete intersection
of dimension $d-5$. The depth of $B$ as a finite $A$-module
is $d-2$: a system of parameters of $A$ is one for $B$.
Thus the depth lemma \cite[Tag 00LX]{Stacks} gives $d-4$.
The same computation for each individual branch on the slice
gives depth $d-6\ge2$, removing the two formal variables.
In $0\to A\to A_t\oplus A_w\to Q\to0$ the last term is nonzero
Artinian, so the depth on the slice is one. Restoring the two
variables gives three.

The individual conductor quotients on the slice are complete
intersections of dimension $d-7>0$: in the first chart impose
$U_0,V_0,W_0,V_1,W_1$ in the $(d-2)$-variable ring used in
Theorem~\ref{double}, and similarly in the second. Their fibre product over $k$
embeds into their direct sum and hence has no nonzero finite-length
submodule. Since $I$ has finite length, it is exactly
$H^0_{\mathfrak n}(R)$, the set of elements killed by some
power of $\mathfrak n$.

The common restriction induces a surjection $R\to Q$ since
$C_i^*\subset\ker\pi_i$. Represent elements of $I$ in $Q^3$ by
\[
 (a,b,c)=(\pi_t u,\pi_t(tu),\pi_w(wv)),
 \qquad u\in C_t,\quad v\in C_w,\quad \pi_tu=\pi_wv .
\]
This is injective by \eqref{kernelpair}. Multiplication by any
element of $R$ acts on all three entries by its common restriction,
since $tu\in A_t$ and $wv\in A_w$. In particular multiplication
by $(a',b',c')$ in $I$ gives $(aa',ba',ca')$.

Write $D=k[t,w]/(t^m,w^m)$ and $K=\ker(Q\to D)$ as above.
The two paired images in Theorem~\ref{double} give
\[
 I\simeq (t^2w^2)D\oplus K^{\oplus3}\quad\text{as $Q$-modules}.
\]
Indeed modulo $K$ the allowed first entries are the intersection
of the two monomial spans, i.e.\ $(t^2w^2)D$, and the triples
are $(h,th,wh)$. All three $K$-entries can be adjusted independently,
including the common first entry by making the same adjustment
on both branches. Explicitly, for any $(k_0,k_1,k_2)\in K^3$
choose the pairs $(k_0,k_1)$ and $(k_0,k_2)$ in the respective
paired images; equality of first entries is the sole gluing condition. Lift mixed monomials to $Q$ with the same
exponents. This section is $Q$-linear and multiplicative:
a mixed monomial with either exponent at least $m$ vanishes in
$Q$, including exponent $m+1$ since the other exponent is at least
two. The three $K$-summands annihilate $I$. Hence for $j\ge2$
the powers identify with $(t^{2j}w^{2j})D$.

On the first summand, powers of $\mathfrak n$ act through
$(t^2,w^2)^jD$. Thus $t^{2+a}w^{2+b}$ has filtration degree
$\lfloor a/2\rfloor+\lfloor b/2\rfloor$ for $0\le a,b\le m-3$.
The six remaining dimensions occur in degree zero.
Finally $\operatorname{Soc}(R)=(0:_R\mathfrak n)$ lies in $I$.
Besides $K^{\oplus3}$, its basis comes from mixed monomials with
both exponents in $\{m-2,m-1\}$. This gives $6+4=10$, including
$m=4$. Counting the powers above finishes the proof.
\end{proof}

\section{Extremal directions and the Jacobian ideal}\label{polar}

\begin{main}[Contact and the singular scheme]\label{D}
Assume \eqref{range}, and let $f$ be the equation \eqref{f}
of Proposition~\ref{split}.
In the ambient local ring with maximal ideal $\mm$, let $J=\Jac(f)$
be the ideal of first derivatives. Then
\begin{equation}\label{twothreshold}
 \min\{j:\mm^j\subseteq\overline J\}=b-1,\qquad
 \min\{j:\mm^j\subseteq J\}=\ell+1 ,
\end{equation}
where the bar denotes integral closure. The difference is
$(r-2)(d-2)/2$.

More precisely, for any nonconstant arc $\gamma$ centered at zero,
put $m=\ord_\gamma\mm$. Then
\begin{equation}\label{max}
 \ord_\gamma J\le(b-1)m,\qquad
 \ord_\gamma J=(b-1)m\quad\Longrightarrow\quad
 \ord_\gamma f=bm .
\end{equation}
Equality is attained for $m=1$ with $x_2=t$, where $x_2$ is
the weight-two coordinate in the eliminated equation.
\end{main}

For $d=9$, $r=4$, $p=41$, a jet on the singular scheme with $x_2=t$ can persist
modulo $t^6$, but not modulo $t^7$. At this maximal order the
ordinary equation holds modulo $t^7$, but not modulo $t^8$.
In contrast, the smallest power of $x_2$ zero in the universal
singular algebra is $13$. Thus a single arc need not detect the nilpotency index.

The rational Catalan coefficient
ideal occurs over characteristic zero in Gorsky
\cite[Section~3 and Theorem~4.3]{Gor}. We supply the operator
calculation needed here in positive characteristic.
For the numerical gradient exponent compare the complex result
of Brzostowski \cite[Theorem~3]{Brz}. In the split complex model
one may give each quadratic variable weight $N/2$, so all weights
divided by $N$ are at most $1/2$. We do not use this theorem in
positive characteristic. We construct extremal arcs, determine the
next obstruction on every extremal arc, and compare with
non-curvilinear test rings.
For contact loci and local zeta functions see \cite{ELM,ZG}.

The equation of the jump locus and the equations of its singular
scheme give different lifting problems. We first find the sharp bound
for the latter on arcs. In this section an arc may be defined over
any field extension of $k$.

\begin{lem}\label{upper}
The inequalities and implication in \eqref{max} hold. At equality
$\ord_\gamma x_2=m$ and the only partial derivative with nonzero
weighted leading coefficient is $f_{x_2}$.
\end{lem}
\begin{proof}
Index the variables $X_w$ by their weights $w$ and set
$\rho=\min_w\ord X_w/w$. Retain the coefficient at order $\rho w$
when integral, using zero otherwise. This gives a nonzero vector
$A$. At least one partial $f_{X_w}(A)$ is nonzero by
Proposition~\ref{split}. By homogeneity the corresponding derivative
on the arc has order $\rho(N-w)$. Therefore
\[
       \ord_\gamma J\le \rho(N-w)\le \rho(N-2)\le m(b-1).
\]
At equality $\rho=m/2$ and only $w=2$ is possible.
Here $A_2\ne0$: a variable of order $m$ has weight at most two
when $\rho=m/2$.
Consequently $Nf(A)=2A_2 f_{x_2}(A)\ne0$, giving
$\ord_\gamma f=\rho N=bm$.
\end{proof}

We next construct equality arcs without taking a ramified parameter.
The counting argument works with other weight spacings as well.

\begin{thm}\label{polarcount}
Fix $2\le i\le r$, $a=\lfloor d/i\rfloor$, $h=\lfloor r/i\rfloor$,
$\alpha=d/r$. With $C=1+\sum_{j=1}^h c_j z^j$, set
\[
 Z_{a,h}:\quad [z^{a+1}]C^\alpha=\cdots=[z^{a+h-1}]C^\alpha=0 .
\]
This is a reduced complete intersection curve, smooth off the origin,
with a point having $c_1\ne0$. It is invariant under scaling with
weights $1,\ldots,h$. The number of nonzero geometric orbits with
stabilizer of order $e$ is zero unless $e\mid\gcd(a,h)$, and otherwise
equals
\begin{equation}\label{neck}
 \frac{e}{a+h}
       \sum_{j\mid\gcd(a,h)/e}\mu(j)
        \binom{(a+h)/(ej)}{h/(ej)} .
\end{equation}
In particular the stabilizer counts agree with those of binary
necklaces with multiplicities $a,h$. No canonical bijection is assumed.
\end{thm}

\begin{proof}
Let $D=[C^\alpha]_{\le a}$. The equations give
\begin{equation}\label{wr}
             CD'-\alpha C'D=\kappa z^{a+h-1}.
\end{equation}
If $\kappa=0$, the multiplicity argument in \eqref{diff} forces $C=1$
since $h<r$. Thus at a nonzero point $C,D$ have full degrees and
are coprime: any common root would be nonzero and would annihilate
the right side. Also $[z^{a+h}]C^\alpha\ne0$, since otherwise the
left side would vanish through degree $a+h-1$.

For a tangent vector at such a point, differentiate
$D=C^\alpha\bmod z^{a+h}$ in the coefficients. Then
\[
             C\,\delta D-\alpha D\,\delta C=\lambda z^{a+h}
\]
for some scalar $\lambda$. If $\lambda=0$, coprimality forces
$C\mid\delta C$, hence $\delta C=0$ by the constant term.
Thus the tangent dimension is at most one, and the scaling direction
is nonzero because $p>h$. The $h-1$ equations have a common locus
of dimension at least one and all its components pass through zero.
This proves the complete intersection assertion and smoothness off
zero. There are no embedded components, so the ideal is radical.
It cannot contain $c_1$ by weights, proving the existence assertion.
The same proof applies if $a,h$ are simultaneously divided by any
common divisor, keeping $\alpha$ unchanged.

Each punctured irreducible component is a single scaling orbit:
the closure of any orbit is parametrized by
$(c_j t^j)_j$ and adds only the origin. Its stabilizer order $e$ is
the gcd of the indices with $c_j\ne0$, and divides $h$ and also $a$
by the full degree of $D$. The weighted Hilbert series of the union
has leading coefficient at $q=1$ given by
\[
 \lim_{q\to1}(1-q)
 \frac{\prod_{j=1}^{h-1}(1-q^{a+j})}{\prod_{j=1}^h(1-q^j)}
                  =\frac{1}{a+h}\binom{a+h}{h}.
\]
Each component contributes $1/e$ since its monomial subring has
all sufficiently large degrees divisible by $e$ and no others;
intersections at zero give finite-length corrections.
For $s\mid\gcd(a,h)$ keep only coefficients of indices divisible
by $s$. On replacing $z^s$ by a new variable the equations are
those for $a/s,h/s$; stabilizer orders divide by $s$. Writing $n_e$
for the desired counts gives
\[
              \sum_{e:\ s\mid e\mid\gcd(a,h)}\frac{n_e}{e}
                   =\frac1{a+h}\binom{(a+h)/s}{h/s}.
\]
M\"obius inversion gives \eqref{neck}. For words of length $a+h$
with $h$ ones the same formula follows by counting repetitions
and dividing by orbit sizes.
\end{proof}

\begin{cor}\label{extremal}
If $i\mid N$, the weighted arcs
\[
       x_{ij}=c_j t^j\quad(1\le j\le h),\qquad
       x_k=0\ (i\nmid k),\qquad y=0
\]
with $c_1\ne0$ attain the maximum Jacobian contact within this family,
namely $N/i-1$ precisely
on $Z_{a,h}$. Their ordinary contact at this maximum is $N/i$.
\end{cor}
\begin{proof}
Here $N/i=a+h+1$ by adding remainders modulo $i$.
The only potentially nonzero partials are the ones at $x_{ij}$;
apart from a common unit scalar, these are
$t^{N/i-j}[z^{N/i-j}]C^\alpha$.
The equations of $Z_{a,h}$ kill all but the first, and that first
coefficient is nonzero by \eqref{wr}. Weighted Euler now gives
the contact with $f$.
\end{proof}

With $i=2$ we may rescale to $c_1=1$. This proves sharpness in
Lemma~\ref{upper}. It also proves the first equality in
\eqref{twothreshold}: apply the valuative criterion for integral
closure of ideals \cite[Theorem~6.8.3]{HS}. Explicitly the same leading
form argument works over every discrete valuation ring centered
at the origin: divide by powers of a uniformizer and pass to the
residue field. At any other center $J$ is a unit. For the reverse
bound we only need that integral dependence survives any ring
map. The extremal arc takes $x_2^{b-2}$ to $t^{b-2}$ but $J$ to
$(t^{b-1})$, an integrally closed ideal in $k[[t]]$.

\begin{cor}\label{directions}
Suppose $r\ge4$. Among arcs $x_2=t$, $x_{2j}=c_j(t)t^j$ for
$2\le j\le h=\lfloor r/2\rfloor$, with odd coordinates and $y$
zero, every ordinary contact order in
$\{b,b+1,b+2,\ldots,\infty\}$ occurs. The leading coefficients
giving contact greater than $b$ form a smooth nonempty hypersurface
in $\AAf^{h-1}$. They are disjoint from those giving maximal
Jacobian contact. For $r=4$ there are exactly $\lfloor b/2\rfloor$
exceptional geometric directions and $\lfloor b/2\rfloor-1$ directions
of maximal Jacobian contact on this chart.
\end{cor}
\begin{proof}
Put
\[
 R(c)=[z^b](1+z+c_2z^2+\cdots+c_hz^h)^{1+d/r}.
\]
Then $f=t^bR(c(t))$. The coefficient of $c_2^{\lfloor b/2\rfloor}$
is nonzero by the same bounds as in \eqref{ray}, and the restriction
to the $c_2$-line has that degree. At a zero of $R$ all derivatives
in the other even coordinates cannot vanish simultaneously:
the odd partials vanish by parity, the quadratic variables vanish,
and weighted Euler would force the $x_2$ partial to vanish as well.
This would contradict isolation. Thus $R=0$ is smooth and nonempty.
At a zero, moving one coefficient with nonzero derivative by $t^a$
gives order $b+a$, and holding all coefficients fixed gives infinite
order. All arcs have the same first jet.

The critical points of $R$ are the points of the polar curve
of Corollary~\ref{extremal} for $i=2$ on the slice $c_1=1$.
They are reduced: that slice is transverse to scaling on the smooth punctured curve of
Theorem~\ref{polarcount}. For $h=2$, $R$ and $R'$ therefore have
disjoint simple roots, and their degrees give the two counts.
\end{proof}

For Example~\ref{cubic} the extremal polar directions with $i=2$
and $c_1=1$ have $R'(\lambda)=0$, namely $\lambda=15,16$ over
$\FF_{41}$. Neither is the exceptional direction $\lambda=36$.
One can follow that exceptional direction to arbitrarily high
ordinary contact, but it does not maximize Jacobian contact.

\smallskip
\noindent\emph{Variable coefficients.}
In Corollary~\ref{directions}, the polar directions count constant
choices. For moving coefficients the Jacobian contact is maximal
if and only if
\[
       \ord_t R_{c_j}(c(t))\ge j-1,\qquad 2\le j\le h .
\]
Indeed $f_{x_{2j}}=t^{b-j}R_{c_j}$, while $f_{x_2}$ has order
at least $b-1$ and the remaining partials vanish. Apply
Lemma~\ref{upper}. For $(d,r,p)=(11,6,71)$ we have $b=9$ and
at $(c_2,c_3)=(39,52)$ one obtains $R=25$,
$R_{c_2}=R_{c_3}=0$, $R_{c_3c_3}=2$. The constant choice gives
Jacobian order eight; replacing $52$ by $52+t$ lowers it to seven
without changing the ordinary order nine.

\subsection*{Transport to binary words}
The equality in \eqref{neck} has a geometric explanation. We give
two versions. One identifies sets with their actions, at the cost
of a choice. The other identifies spaces of functions by a specified
basis, without choosing a path.

The slice $c_1=1$ above can miss entire orbits. In the next
theorem a normalized point satisfies $P_M=1$, with no condition on $c_1$.

\begin{thm}\label{transport}
Put $M=a+h$, $P_j(\theta)=[z^j]C^\theta$, and
\[
 U=\AAf^1_k\setminus
       \{v/u:1\le u\le h,\ 0\le v\le a\}.
\]
The family
\[
  P_{a+1}(\theta)=\cdots=P_{M-1}(\theta)=0,\qquad P_M(\theta)=1
\]
is finite \'etale of degree $\binom M h$ over $U$, with
$\mu_M$ acting by $c_j\mapsto\xi^j c_j$. Both $-1$ and $d/r$
belong to $U$. A choice of \'etale path between them identifies
the normalized polar points, after fixing a generator of $\mu_M$,
with the binary words of length $M$
and content $(a,h)$, equivariantly for rotation and compatibly
with repetitions. Thus one obtains a bijection on necklaces.
Moreover, over $U$ the functions have a common basis
\begin{equation}\label{commonbasis}
          \prod_{j=1}^h c_j^{b_j},\qquad \sum b_j\le a .
\end{equation}
Matching these monomials gives a path-independent equivariant
linear isomorphism of the two function spaces.
\end{thm}
\begin{proof}
Here $p>M$, so use the binomial polynomials through index $M$.
The exclusions at $-1$ follow from $p>M$, and those at $d/r$
from $p>dr$, coprimality and $h<r$.
The Wronskian and tangent arguments of Theorem~\ref{polarcount}
apply with $\theta$ in place of $\alpha$: at a root of $C$ the
identity with $\kappa=0$ would force $\theta$ to be an excluded
multiplicity ratio. In particular the homogeneous system with
$P_M=0$ has just the origin in every geometric fibre. Over the
coordinate ring of $U$ its ideal therefore contains a power of
each $c_j$, by the Nullstellensatz. All sufficiently high weighted
pieces lie in the ideal. Replacing $P_M=0$ by $P_M=1$ reduces
each such piece to lower weight and proves finiteness.
The tangent line before imposing the last test is generated by
scaling, on which $dP_M$ is $M$ at level one. The relative Jacobian
is invertible, proving \'etaleness.

At $\theta=-1$, $D=[1/C]_{\le a}$ satisfies $CD=1-z^M$.
Thus $C$ selects $h$ of the linear factors $1-\xi z$,
$\xi\in\mu_M$, and conversely any selection works. This gives
the degree. A generator orders the factors cyclically. An
isomorphism of the two geometric fibre functors on finite
\'etale covers of $U$ exists by \cite[Tag 0BND]{Stacks}.
Naturality makes the resulting bijection equivariant for every
rotation. For $e\mid\gcd(a,h)$ the $\mu_e$-fixed cover consists
of $C=C_0(z^e)$ and is the same construction for $(a/e,h/e)$
restricted to $U$. At $-1$ this operation pulls factors back
under $\xi\mapsto\xi^e$, or repeats a shorter word. The very
same path respects all these inclusions. Each punctured scaling
orbit meets the normalization $P_M=1$ in a single $\mu_M$-orbit.
This proves the set assertion and transfers the classical subset
cyclic sieving action \cite[Theorem~1.1(b)]{RSW}.

For the basis, work first in a geometric fibre with homogeneous
quotient $R_{a,h}=k[c_1,\ldots,c_h]/(P_{a+1},\ldots,P_M)$.
It is a complete intersection of length $\binom M h$ by weights.
From $C(C^\theta)'=\theta C'C^\theta$ we have
\[
   j P_j=\sum_{i=1}^h ((\theta+1)i-j)c_iP_{j-i},
   \qquad P_{j-i}=0\ \text{for }j<i.
\]
At $j=M$ it gives $c_h P_a=0$ since $\theta h-a\ne0$.
Modulo $c_h$ the last relation is redundant by the same recurrence.
Hence we have a surjection from $R_{a-1,h}$ by multiplication by
$c_h$ onto $(c_h)$, with complementary quotient $R_{a,h-1}$.
Pascal's identity makes the surjection an isomorphism of vector
spaces. Induct from $a=0$ or $h=0$ to obtain \eqref{commonbasis}.
The associated graded of the normalized fibre for the weight
filtration is a quotient of $R_{a,h}$ of the same dimension,
so the basis persists. Fibrewise bases of a finite locally free
module give a basis over $U$. Matching weights preserves the
action and, in particular, the invariant subspaces.
\end{proof}

Matching monomials need not preserve multiplication. For
$(d,r,p,i)=(8,3,29,3)$ one has $(a,h)=(2,1)$ and
$\binom{\theta}{3}c_1^3=1$. Thus $c_1^3=-1$ at $\theta=-1$
but $c_1^3=10$ at $\theta=8/3$ in $\FF_{29}$. The linear
isomorphism fixes $1,c_1,c_1^2$ in these coordinates, so it
cannot carry the full set of primitive idempotents onto the other.

Even on orbits one cannot remove the path choice from this transport.
For $(d,r,p,i)=(9,4,41,2)$, take $c_1=1$. Dividing $P_5$ by
$\binom{\theta}{3}$ gives
\[
  3c_2^2+(\theta-3)c_2+(\theta-3)(\theta-4)/20 .
\]
The discriminant $(\theta-3)(2\theta-3)/5$ is not a square in
$k(\theta)$, giving nontrivial monodromy on these two orbits.
For $(11,4,73,2)$, $a=5,h=2$, all orbits allow $c_1=1$, and
$P_6(21)=25+56c_2+67c_2^2+16c_2^3$ has roots $26,29,64$ in
$\FF_{73}$. On the factor side, Frobenius acts on the three
unordered differences modulo seven up to sign by multiplication
by $73\equiv3\bmod7$, a three-cycle. Thus even the orbit sets
need not admit a Frobenius-equivariant bijection.

\subsection*{Fixing the weight-two coordinate}
Here we impose the original Jacobian equations on coefficients;
no radicals are taken. Index the variables of \eqref{f} by
their weights $w$, with $X_2=x_2$.

\begin{thm}\label{fixedjets}
Fix $e\ge1$, set $L=e(b-1)$ and let $n\ge L$.
Among centered jets modulo $t^n$ with $x_2=t^e$, the scheme
defined by $J\equiv0\bmod t^L$ is nonempty and smooth of codimension
\[
          c_e=\sum_{w>2}\big(e(w-1)-1\big).
\]
It is a disjoint union of affine spaces of dimension
$D=(d-6)(n-1)-c_e$, indexed by the critical points of
$f|_{x_2=1}$, retaining only the ones with odd-weight coordinates
zero if $e$ is odd. Every geometric jet in this scheme lifts to
ambient arcs of Jacobian order exactly $L$ and ordinary order $eb$;
every ambient lift has these orders. The minimum truncation length detecting this condition is $L$, even if $p\mid e$.
\end{thm}

\begin{proof}
\emph{The Hessian on the slice.}
The Hessian of $f|_{x_2=1}$ in the remaining variables is invertible at
every critical point of this restriction. The quadratic block is
invertible, so it suffices to consider $B$, with $x_2=1$.
Put $\alpha=d/r$, $V=B^\alpha$ and $D_0=[V]_{\le d}$.
Then $V-D_0$ starts in degree $d+r-1$, with nonzero coefficient by
isolation of the full critical point. Thus
\[
          BD_0'-\alpha B'D_0=\kappa u^{d+r-2},\qquad \kappa\ne0 :
\]
the term of degree $d+r-1$ cancels, and
$\kappa=-(d+r-1)[u^{d+r-1}]V$ by $BV'=\alpha B'V$.
In particular $B,D_0$ are coprime
and at least one has full degree. A vector in the Hessian kernel
gives $\delta B=O(u^3)$ and $\delta(V-D_0)=O(u^{d+r-1})$, whence
\[
 B\delta D_0-\alpha D_0\delta B
           =\lambda u^{d+r-1}+\mu u^{d+r}.
\]
Subtract from $(\delta B,\delta D_0)$ the pairs
\[
 \frac{\lambda}{\kappa}(uB',uD_0'),\qquad
 \frac{\mu}{\kappa}(u^2B'-ruB,u^2D_0'-duD_0).
\]
These have the required degree bounds and kill the right side.
By coprimality the remainder is $(BP,\alpha D_0P)$ for a polynomial
$P$; full degree in one entry makes $P$ constant, hence zero by
constant terms. The linear coefficient in $\delta B$ is
$-r\mu/\kappa$, so $\mu=0$. The quadratic coefficient is now
$2\lambda/\kappa$ since $x_2=1$, so $\lambda=0$.

\smallskip
\noindent\emph{The reduced locus.}
All critical points on the slice are isolated by the Hessian
calculation, hence finite in number. Those with all odd-weight
coordinates zero exist by Corollary~\ref{extremal} with $i=2$.
Lift a geometric jet arbitrarily to series. Its multiplicity is
at most $e$ because $x_2=t^e\bmod t^n$. By Lemma~\ref{upper},
the Jacobian condition forces multiplicity $e$, equality there
and $\ord_t X_w\ge\lceil ew/2\rceil$. This also proves the
assertions on orders of lifts.

The quadratic block imposes simply $y_j=0\bmod t^L$.
For the other variables put $t=\tau^2$, $x_i=\tau^{ei}A_i(\tau)$
with $A_2=1$ (choose the lift $x_2=t^e$). Then
$A_i(-\tau)=(-1)^{ei}A_i(\tau)$. Since $N$ is even,
$G_i(A)=f_{x_i}(1,A_3,\ldots,A_r,0)$ has the same parity.
The remaining conditions are exactly
\[
       G_i(A)=0\bmod\tau^{e(i-2)}\qquad(3\le i\le r);
\]
the $x_2$ partial already has order at least $L$.
Thus $A(0)$ is one of the stated points. Fix this choice.
All $A_i$ are available modulo $\tau^{e(r-2)}$ since
$2n-er\ge e(r-2)$. In these common truncations the gradient
gives invertible coordinates on the positive-order coefficients:
in each successive order its linear part is the same invertible
Hessian and the remaining terms depend on lower coefficients.
The inverse preserves parity as well. Higher coefficients are free.

For each $i>2$ the initial divisibility gives $\lceil ei/2\rceil-1$
conditions. The gradient imposes $\lfloor ei/2\rfloor-e$ more,
counting the fixed constant coefficient when $ei$ is even:
this is the number of exponents below $e(i-2)$ of parity $ei$.
The contributions sum to $e(i-1)-1$. For the $y$ block the total is
$l(L-1)$, as its weights pair to $N$. This proves the asserted
description after reduction: the linear initial conditions hold
on the reduced locus, and for each leading point the indicated
coefficient changes and their inverses are polynomial.

\smallskip
\noindent\emph{The scheme structure.}
Evaluate the Hessian $H$ in the variables of weight $w>2$ along
a lift with $x_2=t^e$. Include the quadratic block, taking
the $y$-coordinates zero in the Hessian evaluation since it is
independent of them.
For $\Delta=\operatorname{diag}(\tau^{ew})_{w>2}$, homogeneity gives
\[
   H=\tau^{eN}\Delta^{-1} H(A) \Delta^{-1},\qquad
   \ord_t\det H=\sum_{w>2} e(b-w).
\]
Here $H(A)$ is invertible over $k[[\tau]]$ by the first step.
Every entry of $H^{-1}$ thus has pole order in $t$ at most
$e(b-3)$, since every weight in this block is at least three.
The Smith exponents $a_j$ of $H$ over $k[[t]]$ satisfy
$0\le a_j\le e(b-3)<L-1$. The linearization using just the
partials with respect to $X_w$, $w>2$, sends centered variations
modulo $t^n$ to their product by $H$ modulo $t^L$. Its rank is
\[
 \sum_j(L-1-a_j)=(d-6)(L-1)-\ord_t\det H=c_e.
\]
Thus even before adding the rows from the $x_2$ partial, the tangent dimension is
at most $D$. The local dimension is $D$ at each closed point by
the reduced calculation, so the local rings are regular and the
scheme is smooth over $k$ (cf.\ \cite[Tag 0B8X]{Stacks}).
Finally, changing a single $y_j$ by $t^{L-1}$ on an extremal
arc leaves the jet modulo $t^{L-1}$ fixed and lowers the
Jacobian order to $L-1$.
\end{proof}

Over $\FF_p$, let $B_e$ denote the finite reduced scheme of
allowed leading points in Theorem~\ref{fixedjets}. The coefficient
changes over each point are defined over its residue field.
Hence the Hasse--Weil zeta function of this fixed-coordinate jet
scheme is
\[
             \prod_{\mathcal O}
                  (1-p^{D|\mathcal O|}T^{|\mathcal O|})^{-1},
\]
over Frobenius orbits in $B_e(\overline{\FF}_p)$: the count over
$\FF_{p^a}$ is $p^{aD}\#B_e(\FF_{p^a})$. This is distinct from
the local contact series in Section~\ref{jets}.

For $(d,r,p)=(8,3,29)$ one has $v_9=3x_3^3-x_2^3x_3$.
For odd $e$ only the zero leading value of $x_3$ occurs.
For even $e$ the two additional values satisfy $3X^2=1$ and
are interchanged by Frobenius. Thus with $D=2n-7e$ the factor
$(1-29^D T)^{-1}$ is joined by $(1-29^{2D}T^2)^{-1}$ exactly
when $e$ is even.

\section{Jordan strings and lifting obstructions}\label{lifting}

\begin{prop}\label{jordan}
In \eqref{range}, with $E$ multiplication by $-x_2$ on $T$, the
homogeneous Jordan strings start in weights $i\le\ell$ and have
length $\ell-i+1$. Their multiplicities are $h_i-h_{i-2}$, where
\begin{equation}\label{hilb}
 \sum h_i q^i=\prod_{j=2}^{r}\frac{1-q^{N-j}}{1-q^j}
\end{equation}
and $h_i=0$ for $i<0$.
\end{prop}
\begin{proof}
The Hilbert series follows from the regular sequence, with top
weight $2\ell<p$. We include the lowering operator to justify use in
the actual characteristic. Compare the characteristic-zero theory
in \cite{Gor,Stu}. Allow a linear term before centering and write
$B=\prod_{i=1}^r(1-uX_i)$, $P_m=\sum X_i^m$, $\partial_i=\partial/\partial X_i$,
$A=\sum\partial_i$ and $\alpha=d/r$. On symmetric polynomials set
\[
 L=\sum_i\partial_i^2-\alpha\sum_{i\ne j}
               \frac{\partial_i-\partial_j}{X_i-X_j}-\frac{A^2}{r}.
\]
The ordered-pair terms are polynomial by symmetry and $[L,P_1]=0$.
For $V=B^\alpha$, differentiation gives
\[
 LV=(1-1/r)A^2 V,\qquad AV=-duV+u^2 V',\qquad
 Av_j=-(d-j+1)v_{j-1}.
\]
Indeed the interaction on $V$ gives exactly the mixed second
derivatives in $A^2V$. Thus $Av_j,Lv_j$ lie in the coefficient
ideal for $d<j<d+r$.

For the cross terms of the product rule it suffices to test
$P_1,\ldots,P_r$, which generate since $p>r$. The $P_1$ term uses
$Av_j$. For $2\le m\le r$, putting $b'=j+m-2$, one obtains
\[
 \sum_i X_i^{m-1}\partial_i v_j
 = (b'-d)v_{b'}+\alpha\sum_{a=0}^{m-2}P_a v_{b'-a}.
\]
This follows by expanding $\partial_i V=-\alpha uV/(1-uX_i)$ and
using $V\sum_i(1-uX_i)^{-1}=rV-uV'/\alpha$. All indices are greater
than $d$ and at most $d+2r-3<p$. These coefficients vanish modulo the
ideal: the recurrence from $BV'=\alpha B'V$ determines coefficients
through index $p-1$, and by \eqref{diff} the truncated polynomial
satisfies the same recurrence in the quotient, also before centering.
The cross terms from $A^2$ vanish by $Av_j$. This proves descent of $L$.

The commutator with $P_2$ is
$4\,\mathrm{Euler}-4\ell-(4/r)P_1A$. After $P_1=0$ we have
$E=P_2/2$ and $[E,-L/2]=\mathrm{Euler}-\ell$.
In a homogeneous decomposition over $k[E]$, project this identity
onto one summand, of length $s$ starting in weight $i$. Projection
commutes with $E$, so the compressed commutator has trace zero.
Thus $s(i-\ell+s-1)=0$ in $k$. Since $1\le s\le\ell+1<p$ and
$|i-\ell+s-1|\le\ell$, the length is forced. Counting starts in
\eqref{hilb} gives the assertion.
\end{proof}

In particular $x_2^\ell\ne0$, whereas $\mm^{\ell+1}$ vanishes in
$T$ because every variable has weight at least two. Together with
Lemma~\ref{upper} and Corollary~\ref{extremal} this proves
Theorem~\ref{D}. Note that the length $\ell+1$ is a statement
about a possibly non-curvilinear Artin algebra. A homomorphism
$T\to k[t]/t^m$ carrying $x_2$ to $t$ exists exactly for $m\le b-1$:
lift the coordinates to series and apply \eqref{max}, and use an
extremal arc for the converse.

\begin{prop}\label{lift}
Let $S$ be the ambient local ring at zero and $A'\twoheadrightarrow A$
a square-zero extension of local Artin $k$-algebras with kernel $I$.
For an $A$-point $z$ of $f=0$ at the origin the obstruction to
lifting is
\[
           [f(\widetilde z)]\ \in\ I/J(z)I\simeq I\otimes_S T ,
\]
where $\widetilde z$ is any lift of the coordinates and the $S$-action
uses $z$. For a varying target we fix a lift of its equation
to $A'$ before taking the residual. Independence concerns the
coordinate lifts, not the choice of the lifted equation.

For $n\ge1$ let $A_n=S/(f,x_2^n,\mm^{\ell+1})$. Consider the
tautological $A_n$-point and a varying equation
$f_\epsilon=f+\epsilon g_1+\epsilon^2g_2+\cdots$. Given any lift
$Z(\epsilon)$ through order $a-1$, $a\ge1$, its obstruction at
order $a$ is
\begin{equation}\label{res}
 [\epsilon^a] f_\epsilon(\widetilde Z(\epsilon))
          \pmod{J A_n}\ \in\ T/x_2^n T .
\end{equation}
Here all coordinates may move, including $x_2$. In particular the
first-order kernel on $T$ is $x_2^nT$, and the dimensions $D_n$ of
these obstruction spaces recover the Jordan partition. With $D_0=0$,
\[
\begin{aligned}
 D_n&=\sum_{i=0}^{\ell}(h_i-h_{i-2})\min(n,\ell-i+1),\\
 D_n-D_{n-1}&=\#\{\text{strings of length at least }n\}.
\end{aligned}
\]
\end{prop}
\begin{proof}
A change of lifts by $\delta\in I^{\dim S}$ changes the residual by
$df_z(\delta)$ since $I^2=0$; compare \cite[Tag 07YI]{Stacks}.
Thus its class is independent of lifts and vanishes precisely for
a solvable correction. Apply this to the order-$a$ kernel
$\epsilon^a A_n$ between successive truncations. Its module structure
uses the constant term, and $A_n/JA_n=T/x_2^nT$ by
Theorem~\ref{D} and Euler. Quotienting a string by its $n$th step
proves the dimension formula.
\end{proof}

\begin{ex}[A second-order obstruction in the descent family]\label{secondary}
Take Example~\ref{cubic}, write $(x,y,z,w)$ for coordinates of
weights $(2,3,4,7)$, and change the target to $u^{41}(1+\epsilon u^3)$.
Proposition~\ref{split} gives
\[
 f_\epsilon=[u^{14}](1+xu^2+yu^3+zu^4)^{34}
                       (1+\epsilon u^3)^{-33}-3w^2 .
\]
Here $34$ represents $1+1/5$ in the field. Expansion gives
\begin{align*}
 f_\epsilon(0,y,z,w)&=z^2(30y^2+34\epsilon y+5\epsilon^2)-3w^2,\\
 f_\epsilon(0,y+9\epsilon,z,w)&=f(0,y,z,w)+35\epsilon^2 z^2.
\end{align*}
For $g_1=[\epsilon] f_\epsilon$ we have
$g_1+9 f_y\equiv25xy^3\bmod x^2$. This is nonzero in $T/x^2T$:
after eliminating $w$, the only relation from the gradient in
weight $11$ is $f_y$, which contains $yz^2$ with nonzero coefficient.
Thus the first lift exists precisely for $n=1$ among the tests $A_n$.

For $A_1$ no first lift extends to second order. To check independence
from the first velocity $v$, use $df(v)+g_1=0$ at $x=0$.
Terms of weight at most $11$ force the constant term of $v_z$ to
vanish, the coefficients of $1,y,z$ in $v_w$ to vanish, and the
constant term of $v_y$ to be $9$. Indeed the relevant monomials are
$y^2z,w,wy,wz,yz^2$; the defining relation of weight $14$ and
$\mm^{13}$ impose none of these. There is no term of weight one,
and $v_x$ has weight shift at least $-2$. Hence the only velocity
term of shift at most $-3$ is $v_y(0)=9$. Giving $\epsilon$ weight
three shows that the weight-eight part of the second residual
modulo $J$ is always $35z^2$. It is nonzero, since the remaining
gradient generators after eliminating $w$ start in weight ten.

For comparison at an individual point over $k[\delta]/(\delta^3)$
start at $(0,0,\delta,0)$. The lift $(0,9\epsilon,\delta,0)$ has
second obstruction $35\delta^2$ and the gradient at the original
point vanishes. But $(0,9\epsilon,\delta,11\epsilon\delta)$ solves
the equation identically since $3\cdot11^2=35$ in $\FF_{41}$.
It matters which first lift is prescribed.
\end{ex}

\section{All contact orders over finite extensions}\label{jets}

Let $Q$ now denote the cardinality of a finite extension of
$\FF_p$, not the Segre quadric. Here $\cD_p$ denotes its
$\FF_p$-model: use the coefficient equations \eqref{gaps} for
$D=z^p$ with the variables of \eqref{H}. All pivots and coordinate
changes of Proposition~\ref{split} are defined over $\FF_p$, so
the two eliminated variables are uniquely determined over every
$\FF_p$-algebra, including $\FF_Q[t]/(t^n)$. Write $W$ for the
weights of the variables in \eqref{f},
$M=|W|=d-5$ and $\Sigma=\sum_{w\in W}w$.
Use probability Haar measure on $\FF_Q[[t]]^M$ and set
\[
 Z(T)=\int T^{\ord f(X)}\,dX,\qquad
 L(T)=\frac{1-Q^{-1}}{1-Q^{-1}T}.
\]
The zero set has measure zero by induction on the variables. This is
a contact series over a local field, not the Hasse--Weil zeta function.
The denominator bound is consistent with the general theory of
Z\'u\~niga-Galindo \cite[Theorem~3.5]{ZG}. We give the numerator
in terms of point counts of specific coordinate sections.

For $\rho\in\bigcup_{w\in W}w^{-1}\NN$ let
$I=\{w\in W:\rho w\in\mathbb Z\}$, $e=|I|$, and put
\[
 A=\sum_{w\in W}\lceil\rho w\rceil,\quad H=\lceil\rho N\rceil,\quad
 D_I=\#\{x\in\FF_Q^I:f(x,0)=0\}.
\]
Define
\begin{equation}\label{shell}
 C_\rho(T)=
 \begin{cases}
 Q^{-A-e}T^H\big(Q^e-D_I+(D_I-1)T L(T)\big)
                                      &\rho N\in\mathbb Z,\\
 Q^{-A}(1-Q^{-e})T^H L(T)             &\rho N\notin\mathbb Z .
 \end{cases}
\end{equation}
\begin{thm}\label{series}
With each distinct $\rho$ included once,
\[
 Z(T)=\frac{\sum_{0\le\rho<1}C_\rho(T)}{1-Q^{-\Sigma}T^N},\qquad
 \#\cD_p(\FF_Q[t]/t^n)=Q^{Mn}
                   \left(1-\sum_{j=0}^{n-1}[T^j]Z(T)\right).
\]
For arcs centered at zero write $Z_0$ for the series with
$0<\rho\le1$ in place of $0\le\rho<1$. This uses the restriction
of Haar measure on the $M$ remaining coordinates, of total mass
$Q^{-M}$, without renormalizing. The number of jets of $\cD_p$
modulo $t^n$ reducing to the origin is
\[
           Q^{Mn}\left(Q^{-M}-\sum_{j=0}^{n-1}[T^j]Z_0(T)\right)
                 \qquad(n\ge1).
\]
\end{thm}
\begin{proof}
Separate the arcs according to $\rho=\min\ord X_w/w$. Write
$X_w=t^{\lceil\rho w\rceil}U_w$ and let $a$ have entries $U_w(0)$
on $I$ and zero elsewhere. The condition is $a\ne0$, and the
measure multiplier is $Q^{-A}$. Weighted homogeneity makes
$G=t^{-H}f(X)$ integral over $\FF_Q[[t]]$.

If $\rho N$ is integral, $G\bmod t=f(a)$. Some partial at $a$ is
nonzero, and such a partial requires $\rho(N-w)$ integral, hence
$w\in I$. Thus at each nonzero zero of the restriction a new
coefficient can be solved for at every step. Conditional on this
leading vector the additional order has series $T L(T)$.
If $\rho N$ is not integral, take a nonzero partial at $a$, of index
$w_0$. Then $w_0\notin I$ and
$\lceil\rho w_0\rceil-\rho w_0=H-\rho N>0$.
Modulo $t$, $G$ is affine linear in $U_{w_0}(0)$ with slope
$f_{X_{w_0}}(a)$: any further factor outside $I$ in such a monomial
adds a positive rounding error. Hence already the constant term
is uniform, and every next coefficient has a unit pivot. This
gives $L(T)$. Counting the choices of leading entries gives
\eqref{shell}. This argument also describes how free coefficients
can be chosen to impose any subsequent order once a pivot exists;
it does not allow an already prescribed jet to be changed.

Finally $C_{\rho+1}=Q^{-\Sigma}T^NC_\rho$, giving the first formula.
The other two coordinates of Proposition~\ref{split} must be zero;
in the remaining $M$ coordinates survival modulo $t^n$ is exactly
the event $\ord f\ge n$.
The triangular change at $K=1$ fixes the origin.
Reduction to the origin thus means $\rho>0$ on the remaining
coordinates; this gives the stated half-open interval and total mass.
\end{proof}

For $p=Q=41$ and $d=9$, the only sections needed in the integral
case are the full space, the weight-$(2,4)$ plane, and the weight-seven
axis. The counts are $70561$, $81$ and $1$. For $n=1,2,3$ this gives
$70561$, $4865891521$, $335362109518841$ points, respectively.
The computations independently check the formula through $n=6$.

\section*{Computational methods and supplementary material}
The proofs above do not depend on numerical experiments.
We used exact polynomial arithmetic, row reduction and finite-field
enumeration to check the examples and to compare independent
ways of computing the invariants. The classification program
uses elimination for saturation and computes reduced closed
sets. The local computations instead retain nilpotents. They
include the branch intersection, the generators in \eqref{nine}
for $39$ triples at two truncation levels, and the maps on the
graded pieces of the Jacobian algebra.

For the arithmetic checks we enumerated $497364$ base-point-free
pencils in $23$ cases. The factor degrees of gcds of Hasse minors
give the least extension degrees. In ten of these cases, comprising
$169324$ pencils, we also checked the joint counts of
Theorem~\ref{extensions}. A separate computation forms conjugate
pairs over quadratic extensions and recovers the distinct pencils
by row reduction. It checks the two kinds of secants in
Section~\ref{pencils} and the point-count correction in
Corollary~\ref{normcount}. These finite checks test the formulas,
not the exhaustiveness of the geometric arguments.
OpenAI ChatGPT and Codex assisted in developing the mathematical
arguments and designing and implementing these computations.

\smallskip
\noindent\textbf{Supplementary material S1.}
\emph{Exact computations for degree jumps.}
The archive \texttt{Supplement-S1.zip} contains the source code
for the $22$ checks, the reference outputs, a comparison log and
instructions for reproducing them with Python, SymPy and
python-flint. All input data are specified in the programs.

\section*{Declaration of generative AI and AI-assisted technologies
in the manuscript preparation process}
This paper grew out of a variation on the problem I studied in
my two earlier papers on smooth rational quartics \cite{Dja,DjaQ}.
In revisiting those papers, I asked: \emph{What happens to the
least possible degrees of two equations cutting out the curve
set-theoretically if we replace the algebraically closed field of
characteristic zero by one of positive characteristic?} This
question led me to study degree jumps for smooth rational curves
on a quadric.

I used OpenAI ChatGPT and Codex extensively in the research and
preparation of this manuscript. Their assistance included proposing
mathematical statements, developing and checking proofs, locating
references, writing verification programs, and drafting and
revising the text. I take responsibility for the mathematical
claims, references and final wording.

\end{document}